\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,margin=29mm,headheight=14pt]{geometry}
\usepackage{xcolor,listings}
\definecolor{link}{RGB}{25,65,109}
\usepackage[colorlinks,allcolors=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Xuyang Peng},pdftitle={Conservativity of De Morgan Cubical Type Theory in ZFC},pdfkeywords={cubical type theory, homotopy type theory, univalence, conservativity, ZFC, Agda}}
\usepackage{enumitem}
\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\DM}{\mathbb D}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Id}{\mathsf{Id}}
\newcommand{\atp}{\mathsf{apd}}
\newcommand{\Path}{\mathsf{Path}}
\newcommand{\PathP}{\mathsf{PathP}}
\newcommand{\Glue}{\mathsf{Glue}}
\newcommand{\comp}{\mathsf{comp}}
\newcommand{\hcomp}{\mathsf{hcomp}}
\newcommand{\fillbox}{\mathsf{fill}}
\newcommand{\refl}{\mathsf{refl}}
\newcommand{\Eq}{\mathsf{Equiv}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Cor}{\operatorname{Cor}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\Tm}{\operatorname{Tm}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\xto}[1]{\xrightarrow{#1}}
\newcommand{\triv}{\xrightarrow{\sim}}
\newcommand{\cyl}{\mathbin{\square}}
\newcommand{\sSet}{\mathsf{sSet}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title{Conservativity of De Morgan Cubical Type Theory in ZFC}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We compare axiomatic homotopy type theory with a De Morgan cubical theory
with judgmental composition, same-level Glue and quantification in the face
lattice. We prove in ZFC that the interpretation by marked paths
induces an equivalence of the localizations of pure term contexts.
Thus every cubical term of an old type in an old context is connected by
a path to the interpretation of an old term. We construct the universes
on a sequence of sites. A single bound
on the total space over each test object gives closure under dependent
products at singular strong limits. Restriction to the original site
recovers derived section spaces. We use this construction to strictify
the old syntax, realize its universes cubically and compare the
realization with cubical syntax by a universe of correspondences. We treat
a graded core and an explicitly specified cumulative version with the
inductive types of Appendix A.2--A.3 of the HoTT Book. For strict
contextual models with fixed external dimensions we also obtain an
equivalence after localization.

Agda 2.8.0 and 2.9.0 check two closed terms of an empty datatype,
one using mixed-level Glue and the other interval-valued face
quantification.
\end{abstract}
\tableofcontents
\clearpage
\section{Two questions about cubical proofs}

Suppose that a cubical proof uses interval variables internally, but its
statement can be written in ordinary homotopy type theory. Can one remove
the interval from the proof? Kraus \cite[Conjecture 6.1]{K} records the
folklore conjecture in this form. Uemura \cite[\S8]{U} asks for more.
Given the proof, one wants an ordinary proof and a path back to the
given one. At a universe this asks for an old type equivalent to a
specified cubical type. The distinction matters even for closed terms.
A map back to the old syntax can prove existence while forgetting which
component of a term space the proof came from.

We build two towers of sheaf categories over different presheaf
categories. In the first, a three-point interval realizes the
operations of the cubical theory. Each code carries a witness of
classification in the \emph{old syntactic universe}. This
extra witness makes readback possible even for statements quantifying
over universes. In the second, we test the resulting interpretation and
cubical syntax on exactly the same cubes. We relate the tests by a third
family with two projections. Both projections become equivalences, and
composition in the third family projects strictly to the two given
compositions. This recovers the path to the specified proof.

\subsection{The theories and the result}\label{sec:rules}
Write $H_0$ for the graded theory $\mathbb I_U$ of Petrowitsch
\cite[Definitions 4.9, 4.19, 4.21 and Remark 5.2]{P}. At each level it
has $1,\Sigma,\Pi$ with their strict universal properties, intensional
identity with judgmental reflexivity computation, function extensionality
and univalence. Terms of $U_i:U_{i+1}$ are types of level $i$. Lifting a
type preserves its terms, naturally in the context. Operations have level
indices, so the formation operations at different levels can be specified
independently. Identity elimination at its own level suffices here.
We also treat the variant with elimination into higher levels, by
the construction in \S\ref{sec:strictify}. We write $H$ for the
old theory under consideration.

For $C_0$ take the corresponding graded version of Cohen, Coquand,
Huber and M\"ortberg \cite{C}, with the following conventions. All
section numbers for this theory refer to the arXiv version.
\begin{itemize}
\item Dimensions form the free De Morgan algebra. Faces form the bounded
distributive lattice on endpoint assertions with opposite assertions
disjoint. They can restrict contexts. We use the systems, locality,
substitution and composition rules of \S\S3--4. Quantification in a
dimension acts on faces. In disjunctive normal form it discards the
conjunctions fixing that dimension.
\item Use strict unit, pairs and functions, dependent paths as in \S9.2
with both endpoint rules and $\beta,\eta$, and Glue with all equations
of Figure~4. For a code of a Glue type at level $i$, both the base and
the local type must be at level $i$, after any lifts.
Use the composition equations of \S\S4, 6 and~7, including the equation
at a universe, as judgmental equalities.
\item Include the marked identity type of \S9.1 with its constructor,
eliminator and the stated computation and composition equations.
Type, family and motive arguments of rules are retained. New dimension
and face assumptions are external context operations.
\end{itemize}
In $C_0$ the term bijection for a lift is natural also under dimension
substitution and face restriction. We distinguish two conventions.
One can require the cap on a lifted family to be the lift of its cap,
or allow a separate cap operation at the higher level subject to its
own rules. Theorem~\ref{main} covers both. This distinction concerns
lifting a given family. It is separate from requiring formation
operations to commute with raising their inputs, a requirement imposed
in Theorem~\ref{book}.

A \emph{pure} context is built from the empty context by term extensions.
All cubical derivations are allowed in its types, terms and substitutions.
Let $S,B$ be the ordinary categories of old and pure cubical contexts,
respectively. Inverting context homotopy equivalences gives
$Q_H:S\to K_H$ and $Q_C:B\to K_C$. An equivalence here has an inverse
up to identity-type homotopies of substitutions. One may take all the
data at a sufficiently high common level, as explained below.

Let $J_0:H\to C$ interpret identity by marked paths as in
\S\ref{sec:marked}. Write $J$ for its localization.
Both object theories have universes indexed by the natural numbers.

\begin{thm}\label{main}
In ZFC, for $(H_0,C_0)$ the functor $J:K_H\to K_C$ is an equivalence of
$\infty$-categories. For every $\Gamma\vdash_H A$ and every
$J_0\Gamma\vdash_C t:J_0A$ there exist
\[
  \Gamma\vdash_H a:A,\qquad
  J_0\Gamma\vdash_C p:\Path_{J_0A}(J_0a,t).
\]
Every cubical type of level $i$ over $J_0\Gamma$ is equivalent there
to $J_0A'$ for some old type $A'$ of level $i$.
\end{thm}

Section~\ref{sec:extensions} gives the extension to a cumulative theory
with positive unit and pairs on the old side, empty type, binary sums,
natural numbers and a circle. Section~\ref{sec:models} compares
strict contextual models, including the unit of the free extension
at cofibrant models. Section~\ref{sec:agda} isolates two rules in
Cubical Agda that each yield a closed element of an empty type.
Appendix~\ref{sec:agdacode} gives the two complete Agda modules.

\paragraph{Size and the two inverse laws.}
We work in ZFC throughout. The size issue already occurs for sets. If $\lambda$ is singular and
$\kappa_\alpha<\lambda$ are cofinal for $\alpha<\operatorname{cf}\lambda$,
then $\prod_\alpha\kappa_\alpha^+$ has size greater than $\lambda$.
Partition any list of $\lambda$ tuples into blocks of sizes at most
$\kappa_\alpha$ and avoid the entries of block $\alpha$ at coordinate
$\alpha$. Thus bounding each fiber separately loses closure under
dependent products. We enlarge the site at each level so that a
family over a test object has to exhibit one bounded total space.
For two successive small families this gives a single bounded diagram
on which to compute the product.

Restriction $r$ to the original presheaves can change function
objects. We isolate families for which restriction
computes derived products, while preserving lines and partial elements
strictly. This distinction enters both inverse laws.

Let $y'$ denote the Yoneda embedding of $K_C$ restricted to the
ordinary test category $B$. The two calculations of the proof are
\[
\begin{array}{rll}
  \text{in }L(\cE) & jPJQ_H\simeq \gamma r_{\cE} M J_0 \simeq jQ_H
     &\text{on }S,\\[2pt]
  \text{in }\cP(B) & y'JPQ_C\simeq[T_H r_{\cE} M]\simeq[r_{\cQ}(-)_*]
                                \simeq[T_C]\simeq y'Q_C
     &\text{on }B.
\end{array}
\]
In the first row $M$ is a strict cubical model and $j$ embeds $K_H$
fully faithfully in its ambient localization. The functor $P$ is
obtained by factoring $\gamma r_{\cE} M$ on pure contexts through
$j$. The subscripts on $r$ indicate the two presheaf categories
at the bottom of the respective towers of sites.
In the second row $T_H$ tests this model, $T_C$ tests syntax, and
$(-)_*$ is a third interpretation projecting to both.
The outer identifications use the two mapping space calculations
of \S\ref{sec:tests}. The middle ones require the operations of
\S\S\ref{sec:relations}--\ref{sec:operations}, including their
judgmental equations. Since $j$ and $y'$ are fully faithful, the
two rows give the two inverse laws after localization.

\paragraph{Related results.}
Cavallo and Sattler \cite{CS} compare cubical theories with and without
reversal. Their conservativity theorem uses opaque filling operations.
Here the operations on concrete types compute. Kraus
\cite[Theorem 6.3]{K} compares Glue and univalence in a two-level
setting retaining a path interval. Homotopy canonicity
\cite{Boc} concerns components of closed natural numbers.
We use the weak and extensional models of Petrowitsch \cite{P},
building on Nguyen--Uemura \cite{NU} and Apol--Petrowitsch \cite{AP}.
The coherence theorem of \cite[Theorem 5.16]{P} uses inaccessible
cardinals to obtain ambient universes closed under dependent products. For the old comparison we prove the required
initiality directly in ZFC, including the extra constructors of
Theorem~\ref{book}. The same relative classification of families
serves for this proof and for the two cubical models.

\subsection{The interpretation}\label{sec:marked}
A constructor of $\Id_A(a,b)$ consists of a path $p$ and a face $\psi$
on which $p$ is constantly $a$. Write
\[
 m(p)=(p,\bot),\qquad \refl_a=(\langle i\rangle a,\top).
\]
The marked prefix at $i$ is
$(\langle j\rangle p(i\wedge j),\psi\vee(i=0))$.
The eliminator composes in the motive along this prefix, fixing the
reflexivity value on $\psi$. At reflexivity the tube is full, giving
strict computation. Define $\epsilon:\Id_A(a,b)\to\Path_A(a,b)$ by
identity elimination with the constant path at reflexivity. On a
constructor, transport the reflexive comparison along the prefix in the
family comparing $\epsilon$ of the prefix with its underlying path.
This gives $\epsilon(p,\psi)\sim p$, with fixed endpoints. It gives
$\epsilon m\sim\id$. For $m\epsilon\sim\id$ use identity elimination,
varying the mark of a constant path by $(i=1)$ at reflexivity.

The square comparing pointwise application on identities and on paths
via $\epsilon$ commutes by identity elimination. Its path row has inverse
$h\mapsto\langle i\rangle\lambda x.h(x)(i)$ by the two $\eta$ rules.
Pointwise inverses to the vertical arrows assemble by path abstraction.
This gives function extensionality for identity types, using $m$ to
express the inverse laws. Consequently the two notions of equivalence
are equivalent over functions. Convert a quasi-inverse by $m$ or
$\epsilon$ and use propositionality of the equivalence witnesses.
For univalence apply \cite[Corollary 11]{C} to
\[
 \Path_{U_i}(A,B)\xto{m}\Id_{U_i}(A,B)
     \xto{\mathsf{idtoeqv}}\Eq_{\Id}(A,B)
     \longrightarrow\Eq_{\Path}(A,B).
\]
The composite is an equivalence since both totals over the second
endpoint are contractible. The outside arrows are equivalences, giving
the assertion for the middle arrow. Here and below a low path is lifted
by evaluation under a fresh dimension and reabstraction. Products and
pairs after lifting represent the same term operations. This accounts
for the implicit lifts in the display.

\subsection{The old comparison}\label{sec:old}
An arrow $u_i:\widetilde B_i\to B_i$ denotes the localized universal
family. Its pullbacks contain identities and are closed under composition,
dependent product and relative diagonal. The next level classifies both
$u_i$ and $B_i\to1$. Every arrow is classified at some level. Univalence
means that the canonical map from the diagonal to the object of
equivalences between the two pulled-back families over $B_i^2$ is an
equivalence. We call a functor preserving finite limits and dependent
products \emph{logical}.

\begin{lem}\label{old}
For the graded core, $K_H,K_C$ are locally cartesian closed with the
univalent towers just described. The functor $J$ is logical and takes
$u_i^H$ to $u_i^C$. Let $D$ be a small locally cartesian closed
$\infty$-category and $j:K_H\to D$ fully faithful and logical.
Suppose $L:S\to D$ preserves the terminal object, display pullbacks and
dependent products between displays. Suppose $L$ sends reflexivity
maps to equivalences and $L(u_i^{\rm syn})\simeq ju_i^H$ as arrows,
where $u_i^{\rm syn}$ is the syntactic universal display. Then
$L\simeq jQ_H$ naturally on $S$.
\end{lem}
\begin{proof}
Here are details about levels in the localization. In one level take
contexts isomorphic to a closed type at that level and fibrations
isomorphic to displays. Unit and pairs give closure under extension and
composition. This is the single-level $\pi$-tribe argument of
\cite[Proposition 5.3]{P}. Identity elimination factors each map through
its mapping path object and gives the lifting property of reflexivity
against displays. Products preserve fibrations and function
extensionality compares homotopies of functions with pointwise ones.
By the localization theorem for these categories
\cite[\S2]{AP}, terminal objects, display pullbacks and these products
compute the derived ones. The same reasoning applies to $B$ using the
marked eliminator.

Even if old identity elimination is confined to its own level, lifting
preserves homotopies. A contractible $T$ is equal to $1_i$ in $U_i$ by
univalence. Use elimination at level $i+1$ with motive
$X\mapsto\mathsf{isContr}_{i+1}(\uparrow X)$.
The lift of $1_i$ has a unique term in every context. Apply this to
$T=\sum_{y:A}\Id_i(x,y)$ and project the high path from $(x,\refl)$
to $(y,p)$ to the first factor. Conversely high elimination with
motive the lifted low identity gives a low path. The inclusions preserve
display pullbacks and products by the term bijections. Each finite
diagram and each witness of homotopy occurs at a finite stage. Thus the
filtered colimit of these localizations is the localization of the
union, by its mapping-out property. Mapping spaces, also in slices, are
filtered colimits since filtered colimits of spaces commute with finite
limits. This proves the assertions about limits and products at the
union. Every arrow is represented up to equivalence by a display, using
mapping path factorization.

Reflexivity becomes invertible, so identity represents the relative
diagonal. The extensional interpretation of the old rules gives the
claimed univalent towers by \cite[Proposition 4.27]{P}. Indeed
the interpretation takes a syntactic universal family to its localized
display, products to the actual derived products just computed, and
the identity family to the relative diagonal. Hence the localized
univalence term inverts the diagonal comparison above.
The strict interpretation preserves display pullbacks, products and
reflexivity, hence has the stated localized properties.

For the last assertion use Lemma~\ref{initiality}, proved in
\S\S\ref{sec:strictify}--\ref{sec:retract} using only the ambient
constructions of \S\ref{sec:real}. In the weak theory
judgmental computation is supplied by paths of operations at their
universal parameters. The strict initial syntax, restricted to this
theory, is initial among weak models. Both $L$ and $jQ_H$ supply
extensional structures in $D$. All parameters are built by display
pullbacks and products from the universal families. After identifying
those families the two structures are joined by a path by
\cite[Proposition 4.27]{P}. The same uniqueness for higher elimination
follows by restriction along invertible reflexivity.

To see that this compares the \emph{functors}, use Yoneda on both
sides. For $F=L,jQ_H$ the maps
$S(-,X)\to D(F-,FX)$ form objects of the comma category of right
fibrations of \cite[Construction 4.4]{P}. Display pullbacks give
Beck--Chevalley and the products in the signature are computed at both
ends. Thus these maps give a weak model morphism over $F$ by
\cite[Proposition 4.5]{P}. Identify the two targets along the structure
path over $\id_D$. Initiality gives a path of morphisms. Projection to
their bases gives the required natural equivalence.
\end{proof}

\section{Realizing a specified tower}\label{sec:real}
Let $K$ be a small locally cartesian closed $\infty$-category with a
tower as in \S\ref{sec:old}. Our first task is to embed $K$ into a
cubical model with control over the \emph{bases} of the universal
families. Write $L$ also for localization of a model category, and
$\gamma$ for its localization functor.

The construction has two independent inputs. The rooted site gives
an interval and an embedding of space-valued presheaves. Changing the
site gives strict universes. We first combine them for the model
structure at the original site, then use section spaces to realize a
specified tower. Only this last step uses univalence of the specified
families.

Throughout, a small category or simplicial set has a set of simplices.
For a large category of diagrams we use its locally small presentation.
All constructions on it are on given sets of inputs. For instance,
derived mapping spaces of a model category here are computed by
replacements and resolutions for a given pair of objects. To work
simultaneously on a small diagram one may close its objects under
the indicated replacements, finite diagrams and slice operations,
adding a set of choices at each step. The small object arguments
use a regular length chosen after their sets of generators.

\subsection{A site of rooted posets}
Choose a small locally Kan simplicial category $D$ presenting $K$.
Let $\cA$ be its enriched simplicial presheaves with the injective
model structure presenting $\cP(K)=\operatorname{Fun}(K^\op,\cS)$
\cite[Proposition 8.2]{Sh}, \cite[Proposition 4.2.4.4]{HTT}.
For injective transfer, evaluation on the objects of $D$ has both
adjoints and its composite with free extension is a sum of products
with the simplicial homs of $D$, hence left Quillen. The diagram
comparison applies to this small indexing category. Equivalently
one may take the projective presentation and compare by the identity. We will also use this
construction for a small $K$ without assuming local cartesian closure,
in which case we stop at the embedding of $\cP(K)$.
Let $\mathcal A_0$ be a skeleton of finite nonempty posets with a
least element and \emph{all} monotone maps. Define an ordinary site
(with trivial topology) by
\[
 \mathcal B((d,P),(e,Q))=
 \mathcal A_0(P,Q)\times\sSet(NP,D(d,e)).
\]
Here $N$ is the nerve. Compose $(f,u)$ and $(g,v)$ by
$(gf,(v\circ Nf)\cdot u)$ using enriched composition. In
$\cE=\widehat{\mathcal B}$ take
\[
 T=\{\star\leq 0,\ \star\leq 1\},\qquad I(d,P)=\mathcal A_0(P,T).
\]
The endpoints are incomparable. For $b=(d,P)$ we have
$yb\times I\cong y(d,P\times T)$. Thus exponentiation by $I$ is
precomposition, and each such cylinder is connected. Restriction to
the full subcategory with $P=[n]$ is the left adjoint in
\[
                         R:\cE\rightleftarrows\cA:S_0 .
\]
Indeed the arrows $(f,\id)$ give the simplicial structure, and
$(\id,u)$ give the degreewise enriched action. The composition formula
gives precisely its naturality. Right Kan extension gives $RS_0\cong1$,
and $RI$ is constant in $D$ with value $NT$. Compare the restriction
to chains in \cite{SW}.

On the same set $T$ take minimum, maximum and reversal for the
\emph{truth order} $0<\star<1$. They are monotone for the displayed
poset order. For instance meeting with $\star$ fixes $0$ and sends
the remaining points to $\star$. These operations make $I$ a De Morgan
algebra. For $r,s:P\to T$ one has
\[
             r\vee s=1\quad\Longleftrightarrow\quad r=1\text{ or }s=1.
\]
Evaluate at the root, where an endpoint value forces that value
everywhere. The dual argument handles $r\wedge s=0$, and the other
endpoint equations hold pointwise. Applied to generalized elements
this proves the required equalities of subobjects for dimension
substitution. Intersections and unions give the face operations.
On each basic face substitute its fixed endpoints, and glue systems
uniquely on unions. We allow all monomorphisms as semantic faces.

Universal quantification along a cylinder commutes with base change.
Over $yb$, test it on the generic point of $y(d,P\times T)$. This
test preserves binary unions and kills each new endpoint face.
It fixes old faces and preserves intersections, hence agrees with
syntactic deletion. In particular the root of the cylinder is
$(\min P,\star)$.

\subsection{Changing the site}\label{sec:sites}
We give the size construction for an arbitrary small subcanonical
site $A$. Starting with $\mathcal T_0$ a presheaf category, we iterate
the construction
\[
 \mathcal T=\mathrm{Sh}(A)
 \quad\longmapsto\quad
 \mathcal T^+=\mathrm{Sh}(D),\qquad
 R:\mathcal T^+\rightleftarrows\mathcal T:S,\quad R\dashv S .
\]
Here $R$ refers only to this change of site. Write $a$ for an infinite
bound on the number of arrows of $A$, and $|X|$ for the sum of
the sizes of the section sets of $X$. Choose a regular $\mu>a$ and a
singular strong limit $\lambda$ of cofinality greater than $\mu$.
Both bounds may exceed any prescribed set of sizes. For instance
iterate the power-set cardinal function continuously up to a regular
ordinal greater than $\mu$, starting above that ordinal and the
prescribed sizes.

Let $D$ be a small full category of representatives of sheaves of size
less than $\lambda$, including the representables and any specified
bounded objects. We write $y$ for Yoneda at either site. Give $D$ the
coverage by families of fewer than $\mu$ maps jointly epimorphic in
$\mathcal T$. Define
\[
                SY(K)=\mathcal T(K,Y),\qquad RZ(b)=Z(yb).
\]
All boundedness assertions about objects are up to isomorphism.

\begin{lem}\label{site}
The site $D$ is subcanonical. Restriction $R$ preserves limits and
colimits, $RS\cong1$, and $S$ is fully faithful and preserves limits,
dependent products and colimits of diagrams of size less than $\mu$.
If $I\in D$ and $(-)^I$ preserves colimits, so does $(-)^{SI}$.
\end{lem}
\begin{proof}
First $D$ is closed in $\mathcal T$ under subobjects, dependent
products and limits and colimits of diagrams with fewer than
$\operatorname{cf}\lambda$ objects. For $E\to B\xto{p}X$ in $D$,
a section of $\Pi_p E$ over $x:yb\to X$ is a map out of
$yb\times_X B$. Thus
\[
              |\Pi_p E|\le |X|\max(1,|E|)^{a\cdot|B|}<\lambda .
\]
The inputs to the indicated limits and colimits have bounded sum of
sizes. Use tuples for limits and a quotient of a disjoint union for
presheaf colimits. Sheafification of a presheaf $P$ has at most
$2^{a\cdot |P|}$ sections at each object. A section is determined by
the set of all its local representatives $(f,t)$ with $t$ in $P$
on the domain of $f$, by local surjectivity and separatedness.

The covers are stable under pullback and composition by regularity,
and are effective for maps to any sheaf in $\mathcal T$. This proves
subcanonicity and the sheaf property of $SY$. A covering sieve in $A$
gives a cover in $D$. Matching on the sieve implies matching on the
pairwise pullbacks in $D$, since each such pullback is covered by at
most $a$ representables. Thus $RZ$ is a sheaf. Density in $\mathcal T$
identifies $S$ with right Kan extension on presheaves restricted to
sheaves, giving $R\dashv S$ and $RS\cong1$. Restriction preserves
limits pointwise. The product comparison for $S$ follows by
transposing and using
$R(X\times_{SB}SE)\cong RX\times_B E$.

For an epi $Y\to Z$ and $K\to Z$ with $K\in D$, locally lift each
element of $K$ over $A$. Combine the resulting representables in
\emph{one} coproduct $L$ in $\mathcal T$. There are fewer than
$\lambda$ summands, all of size at most $a$, so the sheafification
estimate gives $L\in D$. The single cover $L\to K$ admits the lift.
This proves preservation of epis by $S$. A map from $K$ into a sum
of fewer than $\mu$ objects decomposes $K$ into as many disjoint
subobjects, a cover in $D$. This proves preservation of such sums
(including the empty sum), hence of such unions by images. The
equivalence relation generated by a parallel pair is the countable
union of finite composites of the diagonal, the image relation and
its converse. Images and pullbacks compute these composites.
Preserving the generated relation and the quotient epi with its
kernel pair gives preservation of coequalizers. This proves the
colimit assertion.

Finally $(-)^{SI}$ on sheaves is precomposition by $K\mapsto K\times I$.
On presheaves this preserves colimits. It sends a covering sieve
inclusion on $Y$ to a local isomorphism. Indeed take generators
$Y_k\to Y$ of a covering subsieve and $x:K\times I\to Y$. The maps
\[
                        K\times_{Y^I}Y_k^I\to K
\]
are a cover by the colimit hypothesis and preservation of pullbacks by
$(-)^I$. Locally the entire line factors through a generator. As the
covering sieve inclusions generate sheafification, the precomposition
descends to a colimit-preserving functor on sheaves. Its right adjoint
$\nabla$ has value $\mathcal T^+((yK)^{SI},Z)$ at $K$ on input $Z$,
a sheaf by preservation of the colimit presentations of covers.
\end{proof}

\begin{defn}
A family $q:E\to X$ in $\mathcal T^+$ is \emph{small at this step}
if for every $yK\to X$ its pullback has total space isomorphic to
$yL$ for some $L\in D$.
\end{defn}

\begin{lem}\label{small}
Small families are stable under base change and local on the base for
epis. They include identities and are closed under composition, finite
limits and finite sums in slices, and dependent products of small
families along small families. A map between small objects of a slice
is small. For an arbitrary family there is a largest subobject of
its base over which it is small, stable under base change.
\end{lem}
\begin{proof}
After testing on $yK$, successive small families give
$yM\to yL\to yK$. All the closure assertions now follow from
Lemma~\ref{site} and the bounds on $D$, since $S|_D=y$. For a map
between two small objects test by pulling back the diagram of the
two objects and taking the fiber over the given section.

Write $\eta:1\to SR$ for the unit. An object $P$ is representable
exactly when $|RP|<\lambda$ and $\eta_P$ is invertible. In particular
the naturality square of $\eta$ at a small $q$ is cartesian. Pull
its comparison back to each $yK\to X$ and use left exactness of $SR$
and invertibility of the unit on the two representables.

Suppose $P\to yK$ becomes representable over a cover $yK_j\to yK$,
with restrictions $P_j$. Then $\coprod_j RP_j\to RP$ is epi, so
$|RP|<\lambda$ by the coproduct bound and the local representative
estimate. The unit $\eta_P$ is invertible after pullback over each
$yK_j$, hence invertible. This proves descent, since any epi has
local sections on representable tests. The elements of $X$ passing
the test form a subsheaf by this descent, giving the last assertion.
\end{proof}

\subsection{Relative classification of bounded families}\label{sec:realign}
\begin{lem}\label{realign}
There is a small family $d:\widetilde V\to V$ in $\mathcal T^+$
classifying every small family by a pullback square. Given such a
square on a subobject of the parameter, both its arrows can be
retained exactly.
\end{lem}
\begin{proof}
First work in $\mathcal T$. For a map $p:E\to F$ whose fibers on
sections at objects of $A$ have size less than $\lambda$, call
$g:E\to P$ a label if $(p,g)$ is monic. One fixed sheaf $P$ admits
labels for every such $p$. Choose injections of the individual fibers
into a fixed set of size $\lambda$. At $b$ record for $e\in E(b)$
the labels of all restrictions $e|_f$, indexed by arrows $f$ into
$b$. These tuples restrict naturally by reindexing. They separate
each fiber by the identity coordinate. Sheafify the presheaf of
tuples to obtain $P$, using left exactness to retain the mono.

To extend labels from a subobject we use another fixed sheaf $H$.
For $\kappa=\lambda^+$ take the subsheaf of $(\Omega^P)^\kappa$
of sequences of predicates eventually equal to truth. Indeed bounds
on a covering sieve have supremum below $\kappa$. Let $F_0\into F$,
$E_0=p^{-1}F_0$, and suppose $h:E_0\to H$ is a given label. For
each old section $e$ choose a bound $b(e)<\kappa$ from which its
predicates are true. Put
\[
  t(x)=\sup\{b(e): f:c\to b,\ e\in E_0(c),\ p(e)=x|_f\}
                         \qquad(x\in F(b)).
\]
There are at most $a\lambda$ entries. The rank $t$ decreases weakly
under restriction.

Fix an auxiliary label $g:E\to P$. For sections $e,z$ of $E,P$
at the same object test the condition
\[
 T_\alpha(e,z)=
 \begin{cases}
 h(e)_\alpha(1,z) & e\in E_0,\\
 g(e)=z & e\notin E_0,\ \alpha=t(p(e)),\\
 \top & \text{otherwise}.
 \end{cases}
\]
Declare $\bar h(e)_\alpha(f,z)$ true if on some covering sieve of
the domain of $f$ the condition $T_\alpha(e|_f,z)$ holds after
restriction along every arrow of the sieve. This is a predicate,
natural in $e$, by stability and transitivity of covers. On $E_0$
it recovers $h$ by locality. All coordinates above $t(p(e))$ are true.

For separation suppose $\bar h(e)=\bar h(e')$ over $x$ and induct on
$\alpha=t(x)$. The predicate $\bar h(e)_\alpha(1,g(e))$ holds since
old restrictions have reached their bounds and $g$ is natural. Use
a witnessing cover for the same predicate of $e'$. On each member
of smaller rank use induction. On an old member both sections are old
and $h$ separates them. On every other member of rank $\alpha$ the
test gives equality of the auxiliary labels. Thus $e=e'$ locally,
hence globally.

A label in $H$ gives a pullback square into the membership family
over $\Omega^H$ by taking the subobject $(p,\bar h)$ of $F\times H$.
Conversely the top arrow of such a square supplies the label and
determines the bottom arrow by that subobject. This proves relative
classification in $\mathcal T$ for the indicated maps into a possibly
larger family $\pi$.

For small $q$ in $\mathcal T^+$, $Rq$ satisfies the fiber bound by
testing on the original representables. Restrict any prescribed
square into $S\pi$, extend downstairs and transpose back. The
cartesian unit square of Lemma~\ref{small} makes the result a
pullback. Restrict $S\pi$ to its small locus by that lemma.
All the squares factor uniquely through this restriction, proving
the claim including both boundary arrows.
\end{proof}

\subsection{Boundaries common to all levels}\label{sec:admissible}
Construct $\mathcal T_{n+1}=\mathcal T_n^+$ for level $n$. At each
step include the preceding universes and decoding objects in $D$.
Include also the specified bottom objects used at that step, carried
up by the successive $S$'s. Choose the $\mu$'s increasing and above
the lengths of the bottom constructions to be preserved. The new
classifier is a sheaf of sets on a small site. Its size enters only
the \emph{next} bound.

Write $r\dashv s$ for the composite restriction and right adjoint
to and from $\mathcal T_0$. At the bottom these are identities.
A mono $D'\into X$ is \emph{admissible} if
\[
                       D'\cong X\times_{srX}srD'
\]
by the unit comparison. Such subobjects correspond exactly to
subobjects of $rX$, or maps to $s\Omega_0$ for the bottom truth
values $\Omega_0$. They are small by including the truth map in
the bounds. They are closed under pullback, composition, finite
intersections and finite unions by Lemma~\ref{site}. They are also
closed under universal quantification along \emph{any} $f:X\to Y$.
Indeed for $P\to rX$ adjunction gives
\begin{equation}\label{forall-adm}
 \Pi_f(X\times_{srX}sP)\cong
             Y\times_{srY}s(\Pi_{rf}P).
\end{equation}
In particular pushout products of admissible monos are admissible.
One-step restriction takes admissible monos to admissible monos
by the pullback formula and $RS\cong1$.

For any $c:D'\to Z$ use the relative partial element object
\begin{equation}\label{partial}
             (L_ZD')_z=\sum_{\psi:s\Omega_0}([\psi]\to D'_z).
\end{equation}
Here $[\psi]$ is the extent of $\psi$. The full-domain inclusion
$D'\into L_ZD'$ is admissible, being the inverse image of truth.
The projection to $Z$ lifts against every admissible mono by composing
the two domain inclusions. It is small if $c$ is small. We use this
in particular on a map $U_-\to W$ classifying the preceding decoding
family. Replace $W$ by $L_W U_-$ and pull back decoding. Then the
level map is admissible and any prescribed partial marks on an
admissible boundary extend. We refer to this step as marking the lift.
It also works over a map of side parameters, using the total code
objects for $U_-$ and $W$.

In the cubical applications $I$ denotes the bottom interval and
also its image $sI$ when the level is understood. Each bottom
representable $yb$ has representable cylinder $yb\times I$. The
interval is therefore tiny, meaning that exponentiation by it has
a right adjoint, and remains so by Lemma~\ref{site}. Endpoints,
connections and reversal are carried up by $s$. The endpoint
inclusions are admissible. Formula~\eqref{forall-adm} transports the
bottom face quantifier, including its substitution law. In particular,
if a specified lattice $\F_*\subseteq\Omega_0$ is used for syntactic
faces, we use $s\F_*$ above.

There is a further adjoint $l\dashv r$. Take $lA$ to be the colimit
of $syb$ over the elements $yb\to A$ at the bottom. These $syb$ are
representable at each stage. Thus $rl\cong1$ and
\begin{equation}\label{left}
 l(A\times I)\cong lA\times sI,\qquad
 lD'\cong lA\times_{sA}sD'\quad(D'\into A\text{ a bottom mono}).
\end{equation}
For the first formula use representable cylinders. For the second,
pull back the colimit for $lA$ termwise. Each $yb\times_A D'$ is a
subobject of a bottom representable, hence a colimit of representables
of diagram size at most the bottom site bound. Its $s$ and $l$ images
coincide by Lemma~\ref{site}. This proves the formula and shows that
$l$ takes monos to admissible monos. In particular $r$ preserves
relative line objects, also with specified endpoints. It preserves
partial sections on admissible domains as well. At $yb\to rX$ the
test upstairs is $syb\to X$ and the domain there is $sD'=lD'$ for
a subobject $D'\subseteq yb$. Adjunction identifies exactly the two
sets of partial sections.

\paragraph{Using several levels.}
An object retains the stage at which it was constructed. Maps are
taken at any common higher stage, identified by full faithfulness of
$S$. The objects and maps so obtained form a locally small category.
Every finite diagram can be read at a single stage. All comparisons
for extension, pullback and product are the unique ones preserving
projections, variables and evaluation, so coincide under further
passage up the tower. For strict semantics use contexts given by
lists of extensions with chosen pullbacks. A type is a map to a
code object and a term is a lift to the decoding object. Substitution
is precomposition. An operation is chosen once over its object of
all inputs, including dependent inputs by products in slices.
A classifying square identifies its concrete output with the decoding
by the top arrow. Use this isomorphism in both directions on terms,
so, for example, abstraction and evaluation satisfy the strict
transpose equations. Preserving the whole square on a boundary
preserves these term operations there.

For cumulative operations the previous input object is admissible
in the new one. Type slots require full marks, term slots use the
cartesian decoding squares, and a family slot requires the condition
at every argument by \eqref{forall-adm}. Restrictions on endpoints
and methods then use pullbacks. Thus old parameters can be joined to
other prescribed faces. At higher levels we use the images of the
chosen operations under $S$. Any additional choice is made relative
to the specified old inputs.

\subsection{Composition and the bottom model}\label{sec:ambient}
Write $\delta_e:1\to I$ for an endpoint and $\cyl$ for cartesian
pushout product. At any stage over $\cE$ say that $p$ \emph{has
filling} if it lifts against $\delta_e\cyl i$ for either endpoint
and every admissible mono $i$.
At the bottom these monos are arbitrary. The following construction
uses only the interval, the admissible faces and the size lemmas.

\begin{lem}\label{ambient}
Filling is equivalent to the existence of uniform composition for
admissible faces. At each step there is a classifier of small families
with specified uniform composition, with the relative property of
Lemma~\ref{realign} for structured squares. Its decoding and its base
have filling. The classifiers support the strict core operations.
\end{lem}
\begin{proof}
For $p:E\to X$ form the object $Z$ of lines $x:I\to X$, faces
$\varphi:s\Omega_0$, partial lines $u$ above $x$ on $\varphi$, and
compatible bottoms $a_0$. Lift against
$\delta_0\cyl(Z|_\varphi\into Z)$ once and take the endpoint. This
gives a cap natural in every parameter. Conversely the formula
\begin{equation}\label{fill}
 \fillbox(i)=\comp^k E_{x(i\wedge k)}
 [\varphi\mapsto u(i\wedge k),\ (i=0)\mapsto a_0]\,a_0
\end{equation}
fills the box. Reversal handles the opposite orientation.

To represent the choice of composition for a family on $X$, first
work over $X^I$. Form the dependent product of the output family over
the box inputs above each line, with the tube equation imposed by
an equalizer. Call the result $P\to X^I$. Change of parameter
$X'\to X$ pulls this diagram back along $(X')^I\to X^I$. Therefore
the object representing choices over $X$ is
\[
                         X\times_{\nabla(X^I)}\nabla P
\]
by the tiny interval adjunction of Lemma~\ref{site}, as in
\cite[Theorem 5.2]{LOPS}. Apply this to the family of
Lemma~\ref{realign}. Given an actual operation, transport it along the
classifying square. This supplies the structured code and preserves a
prescribed square with its operation. Identity on the resulting
classifier decodes to the universal family with its composition.

Here are the operations needed to check the computation rules.
For functions fill an argument backwards from the target, then compose
the values on that argument. For pairs fill the first component and
compose the second over the filling. For dependent paths compose
pointwise with both endpoints adjoined to the tube. These are the
formulas of \cite[\S4.5]{C}. For marked paths compose paths and mark
the composite of the terminal mark on the tube with the tube inclusion.
Use the prefix formula of \S\ref{sec:marked} for elimination.
Forgetting the mark lifts against every admissible mono by
composition of the domains. The marked family is small by
Lemma~\ref{small}, since constancy on the mark is an equalizer
of partial lines and $I,s\Omega_0$ are bounded.

For $i:[\varphi]\into X$ and $f:T'\simeq i^*A$, take
\begin{equation}\label{glue}
                A\times_{\Pi_i i^*A}\Pi_i T'.
\end{equation}
Sections are pairs $(a,t)$ with $i^*a=f(t)$. The family is small
by Lemma~\ref{small}, since $i$ is admissible. Its restriction to
the face identifies canonically with $T'$. Prescribe that code and
the identification in relative classification. This gives the
introduction, elimination and full-face equations.

For clarity we spell out the cap of \cite[\S6.2]{C}, also used later.
With varying face $\varphi(i)$, tube face $\chi$, bottom $b_0$ and
tube $b$, compose the unglued data in $A$ to $a'_1$. On
$\delta=\forall i.\varphi(i)$ compose in $T'$ to $t'_1$.
The preservation path of \cite[\S5]{C} compares $a'_1$ with
$f_1(t'_1)$ and is constant on $\chi$. It is obtained by composing
in $A$ with an extra face on which the image of the filling in $T'$
is prescribed. Call it $\omega$. On $\varphi(1)$ extend the partial
element of the contractible fiber over $a'_1$ given by
\[
 [\delta\mapsto(t'_1,\omega),\quad
        \chi\mapsto(b(1),\refl)].
\]
Use the contraction from the center to the partial element as a tube,
composing from the center. Write the result as $(t_1,\alpha)$ with
$\alpha:a'_1\leadsto f_1(t_1)$. Compose from $a'_1$ in $A(1)$ along
$\alpha$ on $\varphi(1)$ and the constant unglued value on $\chi$,
then glue with $t_1$. On $\delta$ this gives exactly $t'_1$, so on
the full face even the chosen operation is the given one.

Finally define composition in the classifier by the code of
\begin{equation}\label{ucomp}
  \Glue[\chi\mapsto(E(1),\mathsf{equiv}^{i} E(\neg i))]\, A_0
\end{equation}
for tube $E$ and bottom $A_0$. The equivalence along the reversed
line uses only the decoded fillings. Full-face computation gives the
boundary, proving filling. For a hierarchy classify the preceding
decoding, mark the lift as in \eqref{partial}, and choose the operations
relative to old inputs and, for Glue, the local face. On their
intersection both prescriptions use the same local code and top
arrow. Formula~\eqref{ucomp} uses this chosen Glue, including marks.
The internal proof of univalence
\cite[Theorem 9 and Corollaries 10--11]{C} now applies.
\end{proof}

Return to the bottom $\cE$. In the next proposition $R$ is again
restriction to chains. Write $\mathcal M$ for monos and put
\[
 \mathcal F=(\{\delta_0,\delta_1\}\cyl\mathcal M)^\pitchfork,\qquad
 \mathcal J={}^{\pitchfork}\mathcal F,\qquad
 \mathcal T=\mathcal M^\pitchfork .
\]
Both weak factorization systems are generated by sets. Indeed each
mono is built by adjoining one element and its restrictions at a
time, using monos with codomain a quotient of a representable.
For the second generating set take pushout products with endpoints.

\begin{prop}\label{embedding}
There is a right proper combinatorial model structure on $\cE$ with
cofibrations $\mathcal M$ and fibrations $\mathcal F$.
For any small $K$ the right derived functor
$\mathbf R S_0:\cP(K)\to L(\cE)$ is fully faithful and logical.
For locally cartesian closed $K$, the composite
$j=\mathbf R S_0\circ y:K\to L(\cE)$ is also fully faithful and
logical.
\end{prop}
\begin{proof}
We verify the criterion of Sattler \cite[Theorem 2.8]{Sa}.
The cartesian cylinder has disjoint endpoints, connections and a
contraction. Monos in this presheaf category satisfy the closure
conditions of \cite[\S3]{Sa}. The class $\mathcal J$ consists of
monos and is closed under pushout product with monos by associativity
and saturation. The span condition and two-out-of-three for trivial
fibrations among fibrations follow from \cite[Corollaries 4.9, 4.6]{Sa}.
For extension of a fibration along a map of $\mathcal J$, choose
one site step with bound above the sizes of the domain and codomain
of that fibration $p$. Then $sp$ is small and has filling by
$r\dashv s$. Classify it by Lemma~\ref{ambient} and restrict the
pullback square by $r$. Both the classifier and its decoding still
have filling by \eqref{left}, since $l$ preserves pushouts.
This classifies $p$ at the bottom by a fibration with fibrant base.
Its code extends along the given map of $\mathcal J$.
For extension of a trivial fibration along
a mono $i$ use $\Pi_i$, since $i^*$ preserves monos and $i^*\Pi_i=1$
up to canonical isomorphism. Finally $\Pi_p$ preserves fibrations for
$p\in\mathcal F$ by the function formula of Lemma~\ref{ambient} applied directly
to families equipped with composition.
Adjunction gives Frobenius. These are the required conditions.

Every object is cofibrant. The cylinder is good since endpoint
inclusions are trivial cofibrations. Model slices compute localized
slices even over nonfibrant bases, by right properness applied to a
fibrant replacement of the base. Pullback along a fibration preserves
monos and trivial monos, so strict products of fibrations compute
derived products. Endpoint-pair evaluation on relative lines is a
fibration by pushout product, and single endpoint evaluation is trivial.

Restriction $R$ preserves monos and sends the generating trivial
cofibrations to objectwise trivial monos since $NT$ is contractible.
Thus $R\dashv S_0$ is Quillen. The derived counit is invertible by
$RS_0\cong1$ and cofibrancy. Besides preserving limits, the right
adjoint satisfies $S_0\Pi_p g\cong\Pi_{S_0p} S_0g$ for fibrations
$Z\xto{g} A\xto{p} B$. Indeed
$R(X\times_{S_0B}S_0A)\cong RX\times_B A$, so both sides represent
the same functor. With $B$ fibrant these compute the derived products.
Yoneda preserves them as well, by testing over each representable
and using preservation of pullbacks.
\end{proof}

\subsection{Section spaces and dependent products}\label{sec:local}
We now use a model structure only at the bottom. The argument applies
to $\cE$ and to the presheaf category $\cQ$ of \S\ref{sec:injective}.
In both, cofibrations are monos, products preserve weak equivalences,
and pushout products of monos with an endpoint are trivial monos.
For $\cE$ these facts follow from the pushout product calculation
in Proposition~\ref{embedding}. For $\cQ$ use Proposition~\ref{replace}
and the contraction of the interval there.

Call a map upstairs an $r$-equivalence if $r$ sends it to a weak
equivalence. For $p:E\to X$ and $A\to X$ use the ordered boxes
\[
        M_X(A,p)_k=(\mathcal T_m)_{/X}(A\times I^k,E),
\]
with the base map constant in the $k$ new coordinates. We use the
ordered box category with both connections and its Kan model of
spaces \cite[Lemma 1.32, Theorems 1.34 and 6.26]{DKLS}.
At the bottom, for fibrant $p$ in the slice, these boxes compute the
derived mapping space. Indeed the left adjoint realizing a box as
$A\times I^k$ takes boundaries to monos and open boxes to trivial
monos by pushout product. Its derived functor is colimit preserving
and sends the point to $A$, hence is tensoring $A$ by spaces.
This identifies the right adjoint and takes vertices to the actual
maps they represent.

\begin{defn}
A \emph{local fibration} is a map $p$ with filling such that
$M_X(-,p)$ takes all $r$-equivalences over $X$ to equivalences of
spaces. A \emph{local trivial fibration} lifts against all admissible
monos.
\end{defn}

\begin{lem}\label{restrict}
These classes are stable under base change and passage to a higher
stage by $S$. Restriction $r$ sends them to fibrations and trivial
fibrations respectively, and $s$ acts in the opposite direction.
For a local fibration there is a natural equivalence
\begin{equation}\label{sections}
              M_X(A,p)\triv M_{rX}(rA,rp).
\end{equation}
A local fibration lifts against admissible monos that are
$r$-equivalences. It is a local trivial fibration if it is an
$r$-equivalence.
\end{lem}
\begin{proof}
Filling makes the boxes Kan and restriction along an admissible mono
a Kan fibration. Transpose an open box lifting problem, using closure
of admissible monos under pushout product. Thus for an admissible
$r$-equivalence the restriction is surjective on vertices. A local
trivial fibration is local since all its section boxes fill even
boundaries, by admissibility of $A\times\partial I^k\into A\times I^k$.
Base change follows by composing the test with the base map.

Use $l$ and \eqref{left} to transpose lifting problems for $r$,
using $rl=1$ for the trivial mono tests. For $s$ use $r\dashv s$
and the bottom mapping space calculation. Similarly $S$ preserves
both classes since one-step restriction preserves cylinders, admissible
monos and the equivalences detected at the bottom. Restrict sections
along $lrA\to A$, an $r$-equivalence. Adjunction and \eqref{left}
identify the result with \eqref{sections} in every degree. If $rp$
is trivial, all these section spaces are contractible. Restriction
along any admissible mono is then a Kan fibration between contractible
complexes, giving the required lift.
\end{proof}

We will repeatedly use three consequences.
First, a map with filling fiberwise homotopy equivalent to a local
fibration is local. Postcomposition takes a cylinder homotopy to
an ordered box homotopy using the Day tensor cylinder (put the new
coordinate first). Conversely an $r$-equivalence between local
fibrations over the same base has a fiberwise homotopy inverse by
\eqref{sections}, applied with both total spaces as tests.
Second, a specified derived section, with an identification on an
admissible boundary with a fixed actual section, has an actual
representative in the prescribed relative component. Indeed the
strict fiber of restriction computes the homotopy fiber. For a union
of two such boundaries the section boxes are a pullback along Kan
fibrations, so the component includes the compatibility on the
intersection. Third, one can extend a chosen composition from an
admissible parameter subobject. In the universal box object $Z$
let $Z'$ consist of boxes whose whole parameter line lies there.
It is admissible by \eqref{forall-adm}. On $Z'$ use \eqref{fill}
and on the tube use its given line. Lift with the bottom against
the endpoint pushout product with the union of these two domains,
then evaluate at the end.

\begin{lem}\label{prod}
Local fibrations are closed under composition, relative lines with
specified endpoints, and $\Pi_a$ when $ra$ is a fibration or, for
$\cQ$, pointwise Kan. Their restrictions compute the corresponding
derived operations. In particular the map induced by evaluation
\begin{equation}\label{rprod}
                        r\Pi_a p\longrightarrow\Pi_{ra}rp
\end{equation}
is a weak equivalence under this hypothesis.
\end{lem}
\begin{proof}
For a composite, the map of section boxes to those of the first
display is a Kan fibration by filling. Over each vertex the fiber
is the section complex for the second display with that base map.
Apply locality to the base and these fibers. Filling is by successive
lifting.

Pullback along $a:A\to X$ preserves admissible monos and
$r$-equivalences by right properness, applied objectwise in the
pointwise Kan case. Thus $\Pi_a p$ has filling by transposition and
Lemma~\ref{restrict}. Locality follows from
\[
                M_X(C,\Pi_a p)=M_A(C\times_X A,p).
\]
Take $C=lK$ for each $K\to rX$ and apply \eqref{sections} on the
right. This tests \eqref{rprod} on all derived mapping spaces in
the slice by \eqref{left}. Downstairs the strict product is derived
since pullback preserves cofibrations and weak equivalences.

For $p$ on $X\times I$, the same adjunction with projection gives
the line family before fixing endpoints (multiplication by the
interval preserves equivalences). The map to the two endpoint values
has filling by an extra pushout product with $\partial I\into I$.
Its locality follows by taking fibers of the Kan fibrations of
section boxes over the endpoint data. Restriction preserves the
line and the endpoint pullback strictly by \eqref{left}. Downstairs
the same pushout products give derived relative paths.
\end{proof}

For example, one can see the need for the hypotheses of
Lemma~\ref{prod} already at the first site change over sets.
Let $V$ be the unstructured classifier and $K=\operatorname{cf}\lambda$.
Then $R(V^{yK})\to(RV)^K$ misses any tuple of codes whose decoded
sizes are cofinal in $\lambda$. A preimage would give a single
bounded total space over $K$.

For local families the path definition of $\Eq$, using contractible
homotopy fibers, therefore computes the derived equivalence object
after restriction. For families with filling, an internal equivalence
gives a fiberwise homotopy inverse and conversely by the path algebra
of \cite[\S\S3--6]{C}. This uses products, pairs, paths and filling
of these families, independently of any code assignment.

\begin{lem}[Equivalence extension]\label{eep}
Let $i:D\into X$ be admissible, $A\to X$ and $T\to D$ local
fibrations and $f:T\to i^*A$ an $r$-equivalence over $D$. Then
\[
                     G=A\times_{\Pi_i i^*A}\Pi_i T
\]
is a local fibration over $X$ and $G\to A$ is an $r$-equivalence
restricting to $f$. Small inputs give a small output.
\end{lem}
\begin{proof}
Choose an internal equivalence structure on $f$ as above. The
composition calculation for \eqref{glue} gives filling of $G$.
The calculation uses all admissible faces also in the tower over
$\cQ$, independently of the smaller class used for syntactic
operations. For the equivalence, replace $T$ in the formula by
$P_f=\{(t,a,p:f(t)\leadsto a)\}$ over $i^*A$ and call the result
$L$. The map $P_f\to i^*A$ is a local fibration by Lemma~\ref{prod}
and an $r$-equivalence by contraction of the free path end and the
hypothesis on $f$. It is locally trivial, hence so is $L\to A$ by
adjunction, since pullback preserves admissible monos.

Embed $G$ in $L$ by constant paths. In $A$ start at the projection
of $L$, follow $p$ backwards on $L|_D$ and extend this homotopy by
filling. Its endpoint together with $t$ gives $k:L\to G$. On $G$
the homotopy is constant over $D$, so with $t$ it gives a homotopy
from the identity to the restricted $k$. On $L$ pair it with the
shrinking paths $v\mapsto p(v\wedge\neg u)$ at time $u$ to obtain
the other homotopy. These are over $X$. Since $L\to A$ has a section
and a contraction onto that section by admissible lifting, $G\to A$
is a fiberwise homotopy equivalence over $X$. Locality follows from
filling. Smallness follows from Lemma~\ref{small}.
\end{proof}

\subsection{Witnesses of classification}\label{sec:witness}
Fix a bottom fibration $p:Z\to Y$, included in the bounds. Let
$V^{\rm c}$ be the classifier with composition of Lemma~\ref{ambient},
with decoding $D$. Form
\[
             W=\sum_{b:sY}\sum_{T:V^{\rm c}}\Eq(D(T),(sp)_b).
\]
The equivalence is a witness for a particular classification at
the bottom. We will also use this definition over $\cQ$.

\begin{lem}\label{square}
The projection $W\to sY$ is a local trivial fibration. Its decoding
is a small local fibration equivalent over $W$ to the pullback of
$sp$. Suppose further that $Y$ is fibrant. Let $F\to X$ be a small
local fibration with composition. A derived pullback square from
$rF$ to $p$ can be represented in its component by a strict
classifying square from $F$ to the decoding over $W$. This holds
relative to an admissible subobject with a given structured square
and a specified boundary identification.
\end{lem}
\begin{proof}
The universal decoding has filling and the displayed witness gives
a fiberwise homotopy equivalence to a local fibration, proving
locality. For lifting along $i:X_0\into X$ admissible over $sY$,
apply Lemma~\ref{eep} to the decoded old family and its witness.
This gives a small family extending it, with the Glue composition
restricting to the prescribed one. The proof that the map to the
target is an equivalence extends relatively. Indeed its proof family
is local by Lemma~\ref{prod}, and restricts to a contractible family
by the equivalence just proved, so is locally trivial. Classify the
family with composition by Lemma~\ref{ambient}, keeping the old
square. This gives the lift to $W$.

For the relative assertion use, over $X$, the local fibration
\[
                    \sum_{b:sY}\Eq(F,(sp)_b).
\]
By \eqref{sections} and Lemma~\ref{prod} its section space is the
space of derived pullback squares, naturally in the parameter.
A bottom map and a fiberwise equivalence specify exactly such a
square, including its top arrow. Take a section in the specified
relative component by the Kan restriction argument following
Lemma~\ref{restrict}. Classify $F$ with its composition by
Lemma~\ref{ambient} relative to the old square and transport the
section across that isomorphism. Composing the resulting top arrow
with the decoding witness recovers the chosen equivalence.
\end{proof}

The result persists after marking a lift by \eqref{partial}, since
the extra coordinate extends relatively. If $p$ is univalent, the
space of derived classifying squares is contractible whenever
inhabited, being a fiber of the map sending a code to its pullback
family. Thus any old structured square may be prescribed as soon as
classification holds on the whole base. We will use the full
relative assertion for a $p$ that may lack univalence in
\S\ref{sec:strictify}.

\subsection{Realizing the old univalent families}\label{sec:realize}
Take fibrations $p_i:\widetilde Y_i\to Y_i$ between fibrant objects
of $\cE$ representing $ju_i$. They are univalent by logicality.
In the tower over $\cE$ construct $W_i$ as above at step $i$.
Start with $U_0=W_0$. Given $U_{i-1}$ with decoding $d_{i-1}$,
include these objects in the next bound. Classify $Sd_{i-1}$ in
$W_i$ by Lemma~\ref{square}, since $ju_i$ classifies $ju_{i-1}$.
Mark this lift to obtain $U_i$ with decoding $d_i$. The projection
to $sY_i$ is locally trivial. In particular
\[
                          \gamma r_{\cE}d_i\simeq ju_i
\]
as arrows, including the comparison of the bases.

For unit, pairs and functions use the actual terminal, composite
and product families, with their specified compositions. They are
small and local. For example the parameter for pairs and functions is
$\sum_{A:U_i} U_i^{d_i(A)}$. Under $\gamma r_{\cE}$ this diagram,
including evaluation, is the image by $j$ of the old parameter diagram
by Lemma~\ref{prod}. Thus the output is classified by $ju_i$, and
Lemma~\ref{square} supplies the code and term isomorphism.
For dependent paths take
\[
 X=U_i^I\times_{U_i^2}\widetilde U_i^2,\qquad
 \widetilde U_i=\sum_{A:U_i}d_i(A).
\]
The path family is small by boundedness of $I$ and local by
Lemma~\ref{prod}. The inclusion of constant base lines is an
$r_{\cE}$-equivalence. After restriction it pulls the equivalence
$r_{\cE}U_i\to(r_{\cE}U_i)^I$ back along a fibration. There the
result represents a relative diagonal, so it is classified. Base
change along an equivalence induces an equivalence on slices,
giving classification over all of $X$. For marked identities use
the locally trivial forgetful map of Lemma~\ref{ambient}.

For Glue use Lemma~\ref{eep} and prescribe the complete local square
on the face. For each of these operations retain old inputs as in
\S\ref{sec:admissible}, taking their union with the face for Glue.
Define composition on $U_i$ by \eqref{ucomp} with this chosen Glue.
Only then encode $U_i$ itself with that composition at the next
level by classification of $Y_i\to1$. This order gives equality of
codes in the universe equation.

\subsection{Readback}
Take $K=K_H$ and let $M$ be this strict cubical interpretation. For
pure contexts $\gamma r_{\cE} M$ lands in the essential image of $j$.
Inductively, an extension is a pullback of $d_i$ along a map between
objects in that image. It is a homotopy pullback and $j$ is fully
faithful and left exact. Context homotopy equivalences go to equivalences
by the path interpretation. Thus there is a functor $P:K_C\to K_H$
with $\gamma r_{\cE} M|_B\simeq jP Q_C$.
Apply Lemma~\ref{old} with the small target $D=K_H$, the identity
embedding and $L=P Q_C J_0$. Its hypotheses can be checked after
applying the fully faithful logical embedding $j$ of
Proposition~\ref{embedding}. Indeed the comparison maps for pullbacks
and products are carried to the corresponding comparison maps there
and $j$ reflects equivalences. Now $jL\simeq\gamma r_{\cE} M J_0$. Marked
reflexivity becomes invertible by forgetting marks, products are
derived products, and the universe condition is $\gamma r_{\cE}d_i\simeq ju_i$.
The lemma and the universal property of localization give
\begin{equation}\label{pj}
                              PJ\simeq\id_{K_H}.
\end{equation}
In particular a cubical section gives an old homotopy section. To
control its image in cubical syntax we next prove $JP\simeq\id_{K_C}$.

\section{Comparing the two interpretations on cubes}\label{sec:tests}

Write $\square$ for the ordered box category with faces, degeneracies
and both adjacent connections, and $\DM$ for the full De Morgan cube
category. The first has no symmetries, diagonals or reversals. It maps
faithfully into the second since the equalities of positive words on
Boolean cubes are distributive lattice equations. Use the Grothendieck
model on $\mathcal M_\square=\widehat{\square}$ and write $|-|$ for
its space under triangulation \cite[Lemma 1.32, Theorems 1.34 and
6.26]{DKLS}. We retain all of $\DM$ for operations, and use $\square$
to detect equivalences.

\subsection{The syntactic test}
For $\Gamma,\Delta\in B$ put
\[
   R_C(\Gamma,\Delta)_n=
         \Sub_C(\Gamma,i_1:I,\ldots,i_n:I\,\mathrel{;}\Delta),
   \qquad y'=Q_C^* y_{K_C}:K_C\to\cP(B).
\]
\begin{prop}\label{syntax-test}
There is a binatural equivalence
$|R_C(\Gamma,\Delta)|\simeq\Map_{K_C}(Q_C\Gamma,Q_C\Delta)$,
identifying a substitution with its vertex. The functor $y'$ is
fully faithful and logical.
\end{prop}
\begin{proof}
A display induces an ordered Kan fibration in the second variable.
The face opposite the missing face gives the bottom, and the other
faces form a tube by systems. Reorder and reverse the dimensions
\emph{in syntax}, fill, and substitute back. Repeat for a telescope.
Thus all the boxes are Kan and display pullbacks compute homotopy
pullbacks. A context homotopy gives a one-box and conversely by
\S\ref{sec:marked}, packing contexts by unit and pairs. Composition
with such a box gives a homotopy in either variable using the Day
cylinder $\square^1\otimes(-)$, putting the new coordinate first.
Hence the space functor descends in both variables.

Fix $\Gamma$. In the display slice over it, take the boxes of strict
sections $S_\Gamma(Y)$ with base constantly the identity. This slice
is again a tribe. Its localization is the slice over $Q_C\Gamma$
\cite[Theorem 7.5.18 and Corollary 7.6.13]{Ci}, and $|S_\Gamma|$
preserves finite limits by the preceding box argument and factorization
through displays. The unique section of the terminal object induces
by Yoneda
\[
 \eta_Y:\Map_{(K_C)_{/Q_C\Gamma}}(1,Y)\longrightarrow |S_\Gamma(Y)|.
\]
On components both sides are strict sections up to fiberwise homotopy,
by the tribe computation \cite[Lemma 2.14]{KL} and by vertices and
edges, respectively. The comparison is the identity on these classes.
Both functors preserve the pullback $1\times_Y1$ based at any such
section. Thus $\Omega_s\eta_Y$ is the comparison on this loop object.
Induction starting with the component computation for \emph{all}
displays gives isomorphisms on all homotopy groups.

Apply this to $\Gamma\times\Delta$. To obtain binaturality use the
vertex map $y_B\Delta\to |R_C(-,\Delta)|$. The target is local and
left Kan extension of the source along localization is representable.
Adjunction gives the binatural comparison. For fixed $\Gamma$ it and
the section comparison take the identity to the same vertex, hence
agree up to homotopy by Yoneda.

Finally $Q_C^*$ is fully faithful and limit preserving. Every
$B/\Gamma\to K_C/Q_C\Gamma$ is also a localization. Indeed replace
$f:X\to\Gamma$ functorially by the projection with fiber
$\sum_{x:X}\Id_\Gamma(fx,\gamma)$. A map $a$ over $\Gamma$ acts by
$(x,p)\mapsto(ax,p)$, and reflexivity gives a natural weak equivalence
to this replacement, also on the display slice. Now test a dependent
product of presheaves over a point $y_B\Gamma\to Q_C^*F$. By the
presheaf slice formula the comparison is restriction of section spaces
along this slice localization. Its restriction functor is fully faithful.
This proves preservation of products and finishes the proof.
\end{proof}

\subsection{A model for the common tests}\label{sec:injective}
Take
\[
 \cQ=\widehat{B\times\DM},\qquad
 \mathcal N=\mathcal M_\square^{B^\op},\qquad
 F\dashv R\dashv S_1,\qquad R:\cQ\to\mathcal N
\]
for the two Kan extensions and restriction. Use the injective model
on $\mathcal N$. In this section $R$ denotes box restriction.
A map is \emph{pointwise Kan} if its restriction is a Kan fibration
at every $b$. The interval $I_*$ is the one-cube of $\DM$, constant
in $B$, so $y(b,n)\times I_*=y(b,n+1)$.

\begin{prop}\label{replace}
There is a right proper cartesian model on $\cQ$ with monos as
cofibrations and equivalences detected by $R$ objectwise. It presents
$\cP(B)$. Pullback along a pointwise Kan map preserves weak
equivalences and computes derived pullback. A weak equivalence
between pointwise Kan families stays a weak equivalence under
arbitrary change of base.
\end{prop}
\begin{proof}
First suppress $B$. Left extension takes a box and its boundary to
$D^n=y_{\DM}n$ and the union of its endpoint faces. This follows by
intersecting faces, and proves that $F$ preserves monos by boundary
generation. For any mono $i:A\into L$ the relative unit
\begin{equation}\label{ru}
                  RFA\amalg_A L\longrightarrow RFL
\end{equation}
is a trivial mono. For a boundary, its two pieces intersect exactly in
$\partial\square^n$ since an ordered map with a constant output factors
through that face. Also $RD^n$ contracts by
$(r,u)\mapsto(r\wedge u_1,\ldots,r\wedge u_n)$ with the Day cylinder.
Thus the unit on a box is an equivalence. By induction the unit on
its boundary is built out of lower dimensional instances of
\eqref{ru}. Pushout and two-out-of-three prove the boundary case.
Saturation gives the general case since $RF$ preserves colimits.

For a Kan fibration $A\to L$, transposition against \eqref{ru} gives
a trivial fibration
\begin{equation}\label{counit}
                RS_1 A\to A\times_L RS_1 L.
\end{equation}
Taking the domain empty in \eqref{ru} shows that the unit is an
equivalence on every object. Thus $RF$ preserves weak equivalences.
Restoring $B$, we apply the injective transfer criterion \cite[Proposition 8.2]{Sh}. Indeed
$R$ has both adjoints and $RF\dashv RS_1$ is Quillen on the
combinatorial category $\mathcal N$ by preservation of monos and weak
equivalences by $RF$. The transferred cofibrations are precisely
monos since $R$ detects them. Model fibrations restrict to injective
fibrations. For the ordered category with \emph{both} connections,
\cite[Proposition 1.35]{DKLS} identifies this as a strict test
category with the test model structure. Thus weak equivalences are
closed under finite products, and the model is proper by the general
test category result \cite[\S1.2]{CiE}. For a trivial mono $i$ and
a mono $k$, the pushout product is mono. In its defining pushout
the pushout of $i$ times the domain of $k$ is a trivial mono, and
its composite with $i\cyl k$ is $i$ times the codomain of $k$.
This gives cartesian pushout product by two-out-of-three.
Restriction preserves products, pushouts and pullbacks, so these
properties pass to $\cQ$. By \eqref{counit} and detection,
$R\dashv S_1$ is a Quillen equivalence. Indeed the counit is
an equivalence on fibrant objects by \eqref{counit}, and $R$ detects
equivalences between the automatically cofibrant objects. Objectwise triangulation is a
Quillen equivalence on the injective diagrams, giving $\cP(B)$.

The last assertions follow objectwise by right properness and
preservation of equivalences between fibrant objects by the right
Quillen pullback functor of slices. In particular products along
pointwise Kan maps preserve model fibrations and compute derived
products on them.
\end{proof}

\subsection{A strict test for the realization}
We need a strict functor on $\cE$ with specified derived values on
$jK_H$. A choice of a representing object for each cubical context
up to equivalence would leave the composition of substitutions to
be constructed. We use all finite subcomplexes of a single resolution.

\begin{prop}\label{pro}
For $K,D,\cE,\cA,j$ as in \S\ref{sec:real}, let
$F:B^\op\times K\to\cS$ preserve finite limits in the second variable.
There is a finite-limit-preserving functor $T_H:\cE\to\cQ$ taking
fibrations and trivial fibrations to pointwise Kan fibrations and
pointwise trivial fibrations. Its derived functor on fibrant objects
satisfies $\overline T_H j\simeq F$ as a diagram on $B^\op\times K$.
\end{prop}
\begin{proof}
Use enriched covariant functors $\cW=[D,\sSet]$ with the projective
model, writing $h^a=D(a,-)$. Take an enriched objectwise injectively
fibrant replacement $y\to Y$ of the Yoneda diagram in $[D,\cA]$.
For a finite projective cell complex $W$ built using
$h^a\times(\partial\Delta^m\into\Delta^m)$ put
\[
 P_W(d)=\Map_{\cW}(W,h^d),\qquad
 \Phi_W(a)=\Map_{\cA}(P_W,Y_a).
\]
Use actual simplicial mapping objects. Evaluation gives $W\to\Phi_W$.
These mapping objects are derived by cofibrancy of $W$, local Kan
fibrancy of $D$ and injective cofibrancy in $\cA$. The object $P_W$
is representable up to equivalence, say by $x_W$. Indeed
$P_{h^a}=y_a$ and finite homotopy colimits of cells turn into finite
limits of representables. Tensoring by a finite simplicial set is
covered by its finite cell decomposition. Hence $\Phi_W$ represents
$\Map_K(x_W,-)$. For any left exact $H':K\to\cS$ we have
\[
                 \Map(\Phi_W,H')\simeq\Map(W,H')
\]
by precomposition. On a representable this is Yoneda, and both sides
turn the indicated finite homotopy colimits into limits since the
left side is $H'(x_W)$.

Present $F$ by a strict enriched diagram and take a projective cellular
replacement $F^c$, with cells indexed by $B(-,c)\times h^a$ times a
simplicial boundary inclusion. These diagram presentations use the
simplicial diagram comparison \cite[Proposition 4.2.4.4]{HTT}
for the small product indexing category. At $b$ the cells split according to
$b\to c$. Let $\mathcal I_b$ be the filtered poset of finite cell
subcomplexes. Each attaching map uses finitely many simplices at
$a$, so by induction every cell belongs to a finite subcomplex.
Under $\alpha:b'\to b$ the image $\alpha^*W$ is still a finite
subcomplex, since whole cells are sent to whole cells by precomposition
on their indices. Taking these images respects composition literally,
including when indices merge.

Set $G_0(Z)(b)=\colim_{W\in\mathcal I_b}\Map_{\cA}(P_W,Z)$.
The enriched comparison
\[
 F^c_b=\colim_W W\longrightarrow\colim_W\Phi_W=G_0(Y_{(-)})(b)
\]
is an equivalence. Filtered colimits here compute homotopy colimits.
Both sides are left exact as space-valued functors, the right side
by commutation with finite limits. Mapping into any left exact functor
gives an equivalence by the finite calculation. This proves the claim
naturally in both variables.

With $S_0$ the right Kan extension of \S\ref{sec:real}, put
\begin{equation}\label{testH}
       (T_H Z)(b,n)=\colim_{W\in\mathcal I_b}
                    \cE(S_0P_W\times I^n,Z).
\end{equation}
Use precomposition with $P_{\alpha^*W}\to P_W$ and substitution of
De Morgan words. This preserves finite limits by filteredness.
Ordered open boxes and boundaries are finite colimits of faces.
At a fixed stage they are realized by the corresponding unions of
endpoint faces. Boundaries give monos and open boxes give pushout
products of endpoints with monos, also after multiplying by $S_0P_W$.
Each lifting problem occurs at a single stage. This proves the
fibration assertions and gives the derived functor by Brown's lemma.

For injectively fibrant $Z$, adjunction and finiteness of $(NT)^n$
give a natural isomorphism of ordered boxes
\[
             (RT_H S_0 Z)(b)_n\cong\sSet((NT)^n,G_0(Z)(b)).
\]
The monotone map $T\to[1]$ sending $\star$ to $0$ and preserving
endpoints preserves the two connections. It induces an equivalence
from ordinary singular boxes to these singular boxes on Kan complexes.
Indeed both realizations preserve boundary cofibrations and open-box
trivial cofibrations by the same face calculation. Their comparison
is an equivalence on representables by contractibility, hence on
boundaries and all cell complexes by gluing. Pass to derived right
adjoints and apply triangulation \cite[Theorem 6.26]{DKLS}.
The enriched functor $G_0$ on fibrant objects has the indicated
localization by taking its simplicial nerve, and the enriched
comparison on $Y$ therefore proves the assertion for $j$.
\end{proof}
\subsection{What the tests preserve strictly}\label{sec:strict}
Take $F(b,x)=\Map_{K_C}(Q_Cb,Jx)$, which is left exact in $x$.
On the cubical side apply $T_C$ to presheaves on the category of
\emph{all} cubical contexts, including dimensions and restrictions.
It is restriction along $(b,n)\mapsto(b,i_1,\ldots,i_n)$. We identify
contexts with their representables. On the realization side put
$T'_H=T_H r_{\cE}$ and on the syntactic side put $T'_C=T_C$.
On pure contexts Propositions
\ref{syntax-test} and \ref{pro} give
\begin{equation}\label{both}
      [T_C(-)]\simeq y'Q_C,\qquad
      [T'_H M(-)]\simeq y'JPQ_C
\end{equation}
where brackets mean localization in $\cQ$. On the right
$r_{\cE}M$ takes pure contexts to fibrant objects by
Lemma~\ref{restrict}. Write $V_{e,i}$ and
$A_{e,i}\to V_{e,i}$ for the tests of the $i$th universe and universal
family on side $e=C,H$. They are pointwise Kan over $1$ and $V_{e,i}$
respectively. Their localized arrows are $y'u_i^C$ and $y'Ju_i^H$,
hence equivalent and univalent. On the realization side this uses
$\overline T_H j\simeq y'J$ directly on the chosen representatives.

Let $\F_*$ be the presheaf of faces generated by the endpoints of $I_*$.
A face on $X$ is a map $X\to\F_*$ and its extent is the subobject
where it is top. Use $I_e,\F_e$ for dimensions and faces before
testing, with $\F_H=s_{\cE}\Omega_0$. We have
\[
 I_*\to T'_e I_e,\qquad \F_*\to T'_e\F_e,\qquad
                    T'_e(Z^{I_e})\cong(T'_e Z)^{I_*}.
\]
On the syntactic side the first two maps just read the dimensions of
the test context. On the other side evaluate words and faces on the
last $n$ factors of \eqref{testH}. The exponential identity in each
case follows by adding one coordinate, using \eqref{left} before
\eqref{testH} on the realization side. Taking fibers gives the identity
for lines above a given line. The face maps preserve quantification
by the deletion formula. They reflect the full face. Indeed $P_W$ is
equivalent to a representable and therefore has a vertex at some $d$.
Test $S_0P_W$ there and set all $n$ coordinates to $\star$. No proper
face contains that point, at any stage of the colimit.

Extents of these faces are closed under composition of inclusions.
Over a representable, split the outer face into basic faces
$\varphi_l$. On each, lift the inner formula to a formula $\psi_l$
independent of the fixed coordinates. The composite is classified by
$\bigvee_l(\varphi_l\wedge\psi_l)$. The formula is determined by its
extent since a face is determined by the basic faces contained in it.
This proves naturality.

For any finite telescope of side data, taking partial data on a face
before testing and then specializing to a face of $\F_*$ agrees with
taking data on its extent after testing. In a representable test a face
is a finite union of lower dimensional representables, with the same
description for intersections, including the empty intersection of
opposite faces. On the syntactic side use the system and locality
rules. On the realization side first use the partial section comparison
following \eqref{left}. Each stage in \eqref{testH} then has the
same finite face diagram with $S_0P_W$ as extra factor. Matching data
use finite limits which commute with the filtered colimit. Take
fibers successively for dependent data and apply Yoneda for arbitrary
$X$. This handles tubes, varying faces and iterated restrictions.

There is an important qualification for function arguments. Retain
the actual tested parameter
\[
             X\longrightarrow T'_e\Big(\sum_{a:U_i}U_l^{D(a)}\Big).
\]
Here $D$ denotes the side decoding before testing. A function
$f_e$ has a strict evaluation $F_e\times_X A_e\to B_e$ where
$F_e$ is the tested function family for this parameter.
Abstraction is applied to a body in the original side model.
In $L(\cQ)_{/X}$ the transpose
\begin{equation}\label{eval}
                   F_e\longrightarrow\Pi_{A_e/X}B_e
\end{equation}
is an equivalence. At the universal parameter on the syntactic side
this follows from Proposition~\ref{syntax-test}, since all the
contexts are pure. On the realization side these objects come from
$jK_H$ after restriction and localization. Use \eqref{rprod} for
the actual evaluation, then logicality of $y'J$.
In both cases it is the actual evaluation that induces the comparison.
Pull back to $X$ using pointwise Kan displays and derived base change.
The same argument applies to iterated parameters. We use
\eqref{eval} only in the derived calculation.

In particular testing a composition, a Glue operation or an eliminator
means applying $T'_e$ to the operation at its full side parameter.
Line arguments, local data and strict compatibility conditions are
preserved by the preceding identifications and finite limits. The
tested path family is literally the family of lines with fixed
endpoints by path $\eta$. The tested Glue family has the pair
description of \eqref{glue} by its introduction and elimination
equations. Tested equivalences come with actual $I_*$-homotopy
inverses by testing the inverse laws. These statements also hold for
the operations on a line, by first taking the parameter over $X\times
I_*$ and then abstracting the dimension.

We now fix the tests of the universes, their decoding families and
all side parameters needed at each level. This is a set of objects
in $\cQ$. We may choose their fibrant replacements and the graphs
of \S\ref{sec:relations} before choosing bounds for the tower over
$\cQ$. Write $r=r_{\cQ}$ and $s=s_{\cQ}$ in that tower. The strict
side functors are
\[
                  L_C=sT_C,\qquad L_H=sT_H r_{\cE}.
\]
The strict comparisons just proved pass through $s$ by
Lemma~\ref{site}, with $I_*,\F_*$ carried up by $s$.
Equation~\eqref{eval} is used after $r$ and localization, also after
base change along the restriction of a new parameter. This order of
construction only requires a size bound on the actual outputs of
\eqref{testH}.

\section{A universe of correspondences}\label{sec:relations}

At the bottom take pointwise Kan families $A_C,A_H$ over $X$ with
specified composition for faces in $\F_*$. Write
$D_A=A_C\times_X A_H$. Factor each family over $X$ by a trivial
mono $\iota_e:A_e\into\widehat A_e$ followed by a model fibration,
and form
\begin{equation}\label{graph}
 E=\Eq_X(\widehat A_C,\widehat A_H),\qquad
 G_f(a,b)=\Path_{\widehat A_H}(f\iota_C(a),\iota_H(b)).
\end{equation}
Here $E$ is fibrant over $X$ and the graph family is fibrant over
$E\times_X D_A$, by products and the relative path fibration.
They compute the derived equivalence object and the homotopy graph.
Both projections of the graph to the sides are weak equivalences
after any change of parameter. Indeed this holds first on the
replacements by mapping path factorization. The comparison into the
product of replacements stays an equivalence by
Proposition~\ref{replace}, and the map of graphs is its pullback
along a fibration. Include these bottom objects and the sides in
the bound for the step under consideration.

\subsection{Simultaneous composition}
In the tower over $\cQ$ write $I=sI_*$ and usually suppress $s$ on
the sides, their faces and their base changes. At $Y\to sX$ denote
the pulled-back sides also by $A_e$ and their product over $Y$ by
$D_A$. A \emph{correspondence} consists of a small local fibration
$R_A\to D_A$ whose projections to $A_e$ are $r$-equivalences,
together with uniform composition over $Y$ for faces of $s\F_*$
projecting strictly to the specified side compositions. We call this
\emph{simultaneous composition}. The projections restrict to pointwise
trivial fibrations since the other side is pointwise Kan and the
vertical map restricts to a model fibration. We use the word
\emph{vertical} for operations over the pair of side values.

\begin{lem}\label{extend}
For any local fibration $R_A\to D_A$, simultaneous composition is
representable under change of parameter. It can be chosen relative to
an admissible subobject of the parameter.
\end{lem}
\begin{proof}
Use the box construction of Lemma~\ref{ambient} with two additional
equations requiring the prescribed projections of the cap. In the
universal box object $Z$, let $Z'$ be the subobject where the
whole parameter line lies in the prescribed part. This is admissible
by \eqref{forall-adm}. Let $D\into Z$ be the tube face. Fill on both
sides by \eqref{fill}, obtaining a line in $D_A$. On $Z'$ the given
simultaneous composition yields by \eqref{fill} a lift projecting to
these very fillings. On $D$ use the tube. Lift against
\begin{equation}\label{extendboxes}
           ((Z'\cup D)\times I)\cup(Z\times\{0\})\into Z\times I
\end{equation}
by vertical filling and take the endpoint. The same proof works for
any admissible $Z'$ with prescribed caps projecting correctly,
provided it is closed under replacing $i$ by $k\wedge i$ and adding
the bottom on $k=0$. These are precisely the boxes in \eqref{fill},
and $k=1$ recovers the prescribed cap.
\end{proof}

\subsection{Classifying a span by its graph}
Over $sX$ form $\Cor_X(A_C,A_H)$ as follows. First choose $f:sE$.
Over all pairs $(a,b)$ of side values choose a small code with
vertical composition and a fiberwise equivalence from its decoding
to $sG_f(a,b)$. Finally choose simultaneous composition for the
total family. Explicitly, use the object $W$ preceding
Lemma~\ref{square} for the graph fibration, take its dependent
product over the two value variables and add the object of
Lemma~\ref{extend}. The first assertion of Lemma~\ref{square}
works over the possibly nonfibrant base of the graph.

\begin{thm}\label{classifier}
The projection $\Cor_X(A_C,A_H)\to sE$ is a local trivial fibration.
Its universal decoding is a correspondence. Conversely every
correspondence can be classified by a strict square, retaining the
whole square and code prescribed on an admissible parameter subobject.
After restriction and localization the equivalence represented by
a code is the span of its projections.
\end{thm}
\begin{proof}
Given a lifting problem for the projection, first pull the admissible
parameter inclusion back to the pairs of side values. Extend the
vertical code and equivalence there by Lemma~\ref{square}. Extend the
simultaneous composition by Lemma~\ref{extend}. The decoding is local
over the pairs by its graph witness and filling. The two projection
claims follow from \eqref{graph}.

Conversely, fix $R_A$ over $Y$ and first choose vertical composition
relative to the prescribed part as after Lemma~\ref{restrict}. The
remaining graph witnesses are sections of
\[
             H=\sum_{f:sE}\prod_{a,b}
                          \Eq(R_A(a,b),sG_f(a,b))
                       \longrightarrow Y ,
\]
where $sE$ is pulled back to $Y$. This is a local fibration by
Lemma~\ref{prod}, since the pair projection restricts to a pointwise
Kan map. After $r$, the same lemma computes the derived object.
In the localized slice, a map of the span to the graph of $f$ over
the pair is a homotopy $f\pi_C\sim\pi_H$, using the identifications
with the replacements. Every such map is an equivalence by either
projection. Hence the space of choices of $f$ and this map is the
fiber over $\pi_H$ of precomposition with $\pi_C$ on equivalence
spaces. It is contractible. This calculation applies after every
base change since the restricted projections are pointwise trivial
fibrations. Thus $H\to Y$ is locally trivial by Lemma~\ref{restrict}.
Extend the witnesses, then use relative classification with
composition, transporting the simultaneous operation too. The
witness identifies $f$ with the given span.
\end{proof}

Apply this at $X=V_{C,i}\times V_{H,i}$ with the two pulled-back
universal families of \S\ref{sec:strict}. Denote the resulting object
by $V_{*,i}$, allowing the marking of the lift below. Its projection
to $sX$ is a local fibration. The two bottom arrows are equivalent
and univalent, so the derived object of equivalences between their
fibers is the diagonal of their common base. Hence both projections
$V_{*,i}\to sV_{e,i}$ are $r$-equivalences. Equipped with simultaneous
composition in \S\ref{sec:operations}, this family is itself a
correspondence at the next step.

For lifting, include all preceding objects in the new bound.
Transport the underlying family along the two side decoding
isomorphisms. Transport simultaneous composition when the side lifts
preserve it. For independent higher compositions apply
Lemma~\ref{extend} with the higher side fillings at the universal
lower code, then classify by Theorem~\ref{classifier}. Either
construction gives the natural term bijection. In the cumulative
case mark the resulting lift by \eqref{partial}. Its projection
to the unmarked classifier is locally trivial, so the theorem
continues to hold. The side inclusions come from bottom monos and
are themselves admissible.

\section{Operations on corresponding terms}\label{sec:operations}

We construct a displayed model over the cubical syntax. Its two side
interpretations $L_C,L_H M$ are fixed throughout. All families
and operations are in the tower over $\cQ$. In this section
equivalences of families and the pointwise Kan condition refer to
their images under $r=r_{\cQ}$. Vertical fibrations are local
fibrations. Over a context $\Gamma$ take
a span
\[
               L_C\Gamma\longleftarrow X\longrightarrow L_H M\Gamma
\]
whose two projections agree on the declared dimensions in the
following sense. The first projection gives each dimension a value
in $I=sI_*$, and its image in $L_H I_H$ is the value on the second
projection. This holds for every dimension word by substitution.
Consequently the two extents of any face agree by
\S\ref{sec:strict}. The empty context has middle object $1$.
For a dimension extension take $X\times I$ using the two dimension
maps of that section. For a face restriction take its extent in $X$.

Write $\bar A:X\to V_{C,i}\times V_{H,i}$ for the two tested codes
of $\Gamma\vdash A:U_i$, precomposed with the projections. Write
$\bar a$ for the paired values of a term $a:A$ in the pulled-back
side families. With $\operatorname{Sec}_X$ denoting strict sections,
the displayed judgments are
\[
 \mathrm{Ty}^*_i(A)=\operatorname{Sec}_X(\bar A^* V_{*,i}),\qquad
 \mathrm{Tm}^*_{A,A^*}(a)=\operatorname{Sec}_X(\bar a^* R_A).
\]
Here $A^*$ is the chosen code and $R_A$ its decoded correspondence.
The universe witness is the code of $V_{*,i}$ itself, so
$\mathrm{Ty}^*_i(A)=\mathrm{Tm}^*_{U_i,U_i^*}(A)$ by decoding.
Write $\mathbf a=(a_C,a_H,a^*)$. Context extension replaces $X$ by
the total $R_A$. A displayed substitution is a map of spans above
the two tested substitutions. Identities and composites are ordinary
identities and composites of maps of sheaves.

More explicitly, for a substitution with middle map $h:X'\to X$,
the third family at the substituted type is obtained by precomposing
the code map with $h$ and pulling the decoding back to pairs of
side values. The third term is precomposition of its section.
A map to an extension therefore consists of a map to the old span,
two side terms over the side maps and a section over their pair.
The last variable is the tautological section. This gives the
comprehension and substitution equations on the nose. A substitution
to a dimension extension pairs its old part with the given dimension
word, whose second projection is correct by the span condition.
A substitution to a restriction factors uniquely through the extent
since the first side substitution satisfies the face. These descriptions
also give weakening and exchange of independent declarations.

Each operation is defined at the object of its parameters, retaining
its side inputs as in \S\ref{sec:strict}. For example, for a dependent
family the parameter consists of the two side parameters, a code for
the domain correspondence, and a family of codes on its total space
over the side evaluations. These objects are formed by products in
slices, pullbacks and equalizers for prescribed equalities. Partial
data and lines use \S\ref{sec:strict}. A choice made at this object
then commutes with all substitutions. All side displays are small
as pullbacks of fixed bounded maps. We check smallness of the third
family by Lemma~\ref{small} and use Theorem~\ref{classifier} to
encode it with the indicated simultaneous composition.

\subsection{Products and pairs}
Unit uses a singleton. Write $B'_e$ for the pullback of $B_e$ to
$R_A$ by $\pi_e:R_A\to A_e$, and $D_B=B'_C\times_{R_A} B'_H$.
For pairs take
\[
 R_\Sigma((a_C,b_C),(a_H,b_H))=
       \sum_{s:R_A(a_C,a_H)}R_B(s,b_C,b_H).
\]
This is a composite of pulled-back fibrations. Each projection factors
through $B'_e$ by two pointwise trivial fibrations. Fill the first
triple, then compose the second triple along it. This computes the
side formulas and respects the projections strictly.

For function values $f_e:F_e$ take
\[
 R_\Pi(f_C,f_H)=
       \prod_{\mathbf a:R_A}R_B(a^*, f_C(a_C),f_H(a_H)).
\]
Pull back $R_B\to D_B$ by evaluation and take product along
$D_F\times_X R_A\to D_F$, where $D_F=F_C\times_X F_H$.
After $r$ the indexing map is pointwise Kan. Thus the product is
local by Lemma~\ref{prod} and small since $R_A\to X$ is small.
By \eqref{rprod} its total object in the bottom localized slice is
\[
         rD_F\times_{\Pi_{rR_A/rX}rD_B}\Pi_{rR_A/rX}rR_B .
\]
The map from $rD_F$ into the base of the pullback is an equivalence
by \eqref{eval} and the equivalences $r\pi_e$. Indeed the two factors
of the target are the products of $rB'_e$ indexed by $rR_A$,
and change of index along $r\pi_e$ identifies them with the two
tested function families. The projections to $rF_e$ are therefore
equivalences since $rR_B\to rB'_e$ are. Abstraction
uses the actual two side abstractions and ordinary abstraction of
the third component over all related arguments. Application and
$\beta,\eta$ follow immediately. For a final argument fill backwards
to $\bar{\mathbf a}_i$ and use
\[
 \comp^i\mathbf B(\bar{\mathbf a}_i)
 [\varphi\mapsto\mathbf f_i(\bar{\mathbf a}_i)]\,
                 (\mathbf f_0(\bar{\mathbf a}_0)).
\]
Projection gives precisely function composition on each side.

\subsection{Dependent paths}
For a correspondence on $X\times I$ use the family of lines
$v(r):R_{A(r)}(p_C(r),p_H(r))$ with the two specified endpoints
$a_0^*,a_1^*$. This is small by boundedness of $I$ and is a local
fibration over the side paths by Lemma~\ref{prod}. Restriction
preserves the line object and endpoint pullbacks by \eqref{left}.
The endpoint and abstraction equations are literal. For the projection test temporarily free the endpoints.
For $Z=R_A,A_e$ the relative line object $\operatorname{Line}_X Z$ maps to
$Z_0\times_X Z_1$ by a pointwise Kan map. On the sides this is the
tested path display. On the middle object use the fibration just
proved followed by the pulled-back side displays.
Evaluation $\operatorname{Line}_X Z\to Z_0$ is an equivalence. Fill from the initial
value with empty tube for the inverse. For a line $u$ use the tube
$(s=0)\mapsto u$ to interpolate between it and the chosen filling.
This works simultaneously by \eqref{fill}. Thus $\operatorname{Line}_X R_A\to\operatorname{Line}_X A_e$
is an equivalence, as is the map on endpoint pairs. Pulling back to
the prescribed endpoints gives the projection claim. Composition at
$r$ is
\[
 \comp^i\mathbf A(i,r)
 [\varphi\mapsto\mathbf p_i(r),(r=0)\mapsto\mathbf a_0(i),
       (r=1)\mapsto\mathbf a_1(i)]\,(\mathbf p_0(r)).
\]

\subsection{Marked identities}\label{sec:markop}
On the syntactic side an identity variable has no visible mark.
We need an admissible subobject on which to impose the computation
for marked constructors. Write $P_e$ and $I_e'$ for the two path and identity
families for fixed endpoints, and $D_I=I_C'\times_X I_H'$.
Let $D$ consist of triple paths $\boldsymbol\omega$ and one face
$\psi:s\F_*$ on which the triple is constantly the first endpoint.
It maps to $D_I$ by the two side constructors. Erasing the mark on
$D$ is a homotopy equivalence to $R_{\Path}$, by varying it as
$\psi\wedge(i=0)$. On each side $m_e,\epsilon_e$ are homotopy
inverses by \S\ref{sec:marked}. Thus $D\to I_e'$ is an equivalence
after every base change on $X$.

Pull $R_{\Path}$ back by $(\epsilon_C,\epsilon_H)$ to a fibration
$S'\to D_I$. Its projections to $I_e'$ are equivalences by right
properness and the side equivalences. To get $d:D\to S'$ over $D_I$,
lift the two homotopies from $\omega_e$ to
$\epsilon_e(\omega_e,\psi)$ starting at the given triple path.
The family $D$ is small over $X$ by the equalizer imposing
constancy on the mark. Thus $d$ is small by Lemma~\ref{small}.
Apply \eqref{partial} over $S'$ itself, putting
\[
                         O=L_{S'}D,\qquad D\into O .
\]
The full mark identifies the given constructor with an admissible
subobject, including its specified $S'$ coordinate. The projection
$O\to S'$ is locally trivial. Thus $O\to D_I$ is a small local
fibration and the projections to $I_e'$ are pointwise trivial
fibrations after restriction. It follows that $D\into O$ is an
admissible $r$-equivalence, also after arbitrary change of $X$.

Take $R_{\Id}=O$. On boxes whose bottom and tube lie in the constructor
subobject, an admissible condition by quantification along the
tube domain in \eqref{forall-adm}, prescribe the path composition with terminal mark
$\varphi\wedge\psi_1$, where the second face is given on the tube.
The composite face was described in \S\ref{sec:strict}. The mono
ensures agreement of the read-off data on overlaps. Such boxes are
closed under the reparametrization in \eqref{fill}. Extend by
\eqref{extendboxes}. In the universal elimination problem the two
side values of $J$ are fixed. Over the constructor subobject prescribe
the third value by the simultaneous formula
\[
 \comp^i\mathbf Y\big(\boldsymbol\omega(i),
   (\langle j\rangle\boldsymbol\omega(i\wedge j),\psi\vee(i=0))\big)
               [\psi\mapsto\mathbf z]\,\mathbf z.
\]
The required section of the pulled-back motive correspondence extends
along $D\into O$ by Lemma~\ref{restrict}. The inclusion remains
an admissible $r$-equivalence after adding the
motive and reflexivity parameters and allowing the second endpoint
to vary, since the proof above was over their universal base.
The full mark gives strict computation.

\subsection{Glue and universe computation}
Let $\mathbf f:\mathbf T\simeq\mathbf A$ be given on a face
$\varphi$ and write $G_e$ for the two Glue types. Pull $R_A$ back
along the two ungluing maps to a fibration $F'$ over $D_G$.
Ungluing and the two side functions are homotopy equivalences by
\cite[Theorem 9]{C} and the tested inverse data. Since the side
displays are pointwise Kan, $D_G\to D_A$ is an equivalence.
Right properness gives $F'\simeq R_A$, so $F'\to G_e$ are equivalences.
On the face the map $f^*:R_T\to F'|_\varphi$ is an equivalence by
comparison of projections. Apply Lemma~\ref{eep} to obtain
\[
                R_G=F'\times_{\Pi_\varphi F'|_\varphi}\Pi_\varphi R_T .
\]
It is small and local over the pair and has the required projection
equivalences. Its sections are exactly the pairs of
witnesses $a^*,t^*$ with $a^*|_\varphi=f^*(t^*)$. This proves the
ungluing, introduction and $\eta$ equations.

Use the entire cap calculation following \eqref{glue} on triples.
The preservation path and extension in a contractible fiber use
only the previously defined operations. Both projections consequently
give the specified side caps, and the cap on the full face is the
given cap in $\mathbf T$. Classify by Theorem~\ref{classifier}
retaining the full square on this face. This gives the full-face
equality on codes. Define the simultaneous composition of $V_{*,i}$ by
\eqref{ucomp} on triples. The equivalence along the line uses the
decoded operations, so this definition precedes encoding $V_{*,i}$
at the next level. Its two projections are exactly the two universe
compositions.

If the operations commute strictly with lifts and side lifts are
inclusions, prescribe each choice also on the previous parameter
object. For Glue take its union with the face. For $d$ in
\S\ref{sec:markop} retain the whole lifted homotopy on old parameters
by pushout product with an endpoint. For elimination the inclusion
$D\cup O_{\rm old}\into O$ is an admissible $r$-equivalence by
pushing out the restricted inclusion on old inputs and applying
two-out-of-three after $r$. For composition add the boxes with base line in
the old parameters, a condition closed under \eqref{fill}. This
proves strict compatibility at successive levels.

\subsection{The natural equivalence and its fibers}\label{sec:end}
The constructions give a model of the cubical judgments. In particular
the third coordinate of a system is the unique gluing of sections on
the extents. To check locality, restrict each parameter to the
intersection of two basic faces. By induction on the expression it
is the same parameter there, including under a binder since extension
commutes with restriction. Thus the same universal choice gives
equal outputs on the intersection. For systems refine both covers
by their pairwise intersections. The empty cover gives the unique
empty section. This also proves locality of equality of entire codes.
The projections preserve the indicated side operations strictly.
Consequently interpretation by initiality gives a functorial span for
all substitutions, with the prescribed side functors. We write $(-)_*$ for the middle
object of this interpretation.

\begin{proof}[Proof of Theorem~\ref{main}]
Apply $r_{\cQ}$ to the span. On pure contexts both legs are
equivalences. At $1$ this
holds by construction. At an extension each leg factors as
\[
 rR_A\longrightarrow rX\times_{rL_e\Gamma_e}rL_e(\Gamma_e.A_e)
           \longrightarrow rL_e(\Gamma_e.A_e),
 \qquad (\Gamma_C,\Gamma_H)=(\Gamma,M\Gamma).
\]
The first map is a projection of a correspondence. The second pulls
back the preceding leg along a pointwise Kan map. Induction uses only
pure extensions while allowing arbitrary cubical derivations of the
substitutions. With \eqref{both} this yields on $B$
\[
                y'Q_C\simeq [r_{\cQ}(-)_*]\simeq y'JPQ_C.
\]
Full faithfulness of $y'$ and the universal property of $Q_C$ imply
$\id_{K_C}\simeq JP$. Combine with \eqref{pj}.

Now use the induced equivalence of slices over $Q_H\Gamma$ and
$Q_CJ_0\Gamma$. It gives an equivalence on the spaces of sections of
the given display and its image. Lift the component of $t$.
The component and its finite witnessing data occur in a common finite
level. In the display slice the tribe computation of components gives
an actual section $a$, with its original type by the term bijections.
Its image is homotopic to $t$ \emph{over the identity of the base}.
This is the required path by \S\ref{sec:marked}. Apply the assertion
to $U_i$ and transport along the resulting universe path for the type
claim.
\end{proof}

\section{Cumulativity and the inductive types of the Book}\label{sec:extensions}

We now vary the old syntax, then extend both strict cubical
constructions. There is a reason to treat the steps separately.
In the old syntax we must compare a strict initial model with a
weak one, preserving the component of the computation witnesses.
In the cubical constructions the desired computations concern
particular caps and particular side terms.

\begin{thm}\label{book}
Theorem~\ref{main} holds also for the following pair.
\begin{enumerate}
\item On the old side use the second presentation in
\cite[Appendix A.2--A.3]{Book} with implicit typing arguments supplied.
Unit and pairs have dependent eliminators with judgmental $\beta$,
functions have judgmental $\beta,\eta$, and identity has judgmental
reflexivity computation. Include empty type, binary sums, natural
numbers, the circle, function extensionality and univalence. Circle
elimination computes judgmentally at the point and propositionally
on the loop.
\item On the cubical side keep strict unit and pairs. Add the
corresponding ordinary inductive types with dependent elimination and
judgmental constructor equations. Composition on a box of zeros is
zero, on a box of successors it is the successor of the composite,
and on a box in one summand it is the same injection of the composite.
For the circle take a point and a path loop, homogeneous composition
as composition, and strict elimination on the point, the loop and
homogeneous composition as in \eqref{hit} below.
\item On both sides lifts preserve terms and commute strictly with
the operations on raising their inputs to a common higher level.
The universe in each univalence axiom is fixed. On the cubical side
codes lift by inclusions. Elimination may take place at any sufficiently
high common level.
\end{enumerate}
The same proof permits omission of any of the added ordinary types
or the circle together with its rules on both sides.
\end{thm}

For the interpretation, the old unit eliminator returns the point
method and pair elimination uses the method on the two projections.
For the circle interpret the loop $p$ by $m(p)$. Write
$L(z)=\PathP_{i\mapsto Y(z(i))}(a,b)$. For $\alpha:\Id(x,y)$
identity elimination with $\epsilon$ at reflexivity gives
\[
  \theta_\alpha:\Id(\mathsf{transport}^Y_\alpha(a),b)
                                   \simeq L(\epsilon\alpha).
\]
A second elimination compares $\theta_\alpha(\atp_g\alpha)$ with
$\langle i\rangle g((\epsilon\alpha)(i))$. Transport $\theta_{m(p)}$
along the fixed-endpoint comparison $\epsilon m(p)\sim p$ of
\S\ref{sec:marked}, marked by $m$. The resulting $\widehat\theta_p$
takes $\atp_g(m(p))$ to $\langle i\rangle g(p(i))$ up to identity,
by dependent action on that comparison. Send the old loop method
through $\widehat\theta_p$ and apply cubical elimination. Its judgmental
loop equation gives the old propositional computation by the inverse
equivalence.

\subsection{Localization with positive pairs}
At a fixed level take finite display telescopes and their isomorphic
copies as fibrations. For a telescope $\Delta$ over $\Gamma$, packing
with nested sums and final unit gives
\[
 \Gamma.\Delta\xto{p}\Gamma.|\Delta|\xto{q}\Gamma.\Delta,\qquad
 qp=1,\quad h(t):p(qt)=t,\quad h(py)\equiv\refl.
\]
The last two assertions follow by successive pair and unit elimination.
For $f:X\to Y$ factor through
$(x:X,y:Y,u:p(fx)=p(y))$ by reflexivity. The first map is anodyne,
meaning it lifts on the left of all fibrations, and stays so under
pullback by fibrations. Indeed first replace $y$ by $t:|Y|$ and
$p(y)$ by $t$. Abstract any additional telescope of parameters by
iterated $\Pi$, extend by based identity elimination and apply to the
parameters. For multiple target coordinates proceed successively.
Based elimination follows by contracting the singleton with strict
computation at the center. The original factorization is a retract
of this one by
\[
            (x,t,v)\longmapsto (x,qt,v\cdot h(t)^{-1}),
\]
using composition computing on a reflexive right factor. Pull back
the extra parameters along the retraction to obtain the same retract
on base changes. Every anodyne map is a retract over its target of
the first part of its own factorization. This verifies the tribe
axioms \cite{Joyal}.

Products in display slices are obtained coordinate by coordinate.
For $C(x),D(x,c)$ take $f:\prod_x C(x)$ followed by
$g:\prod_x D(x,f(x))$. Transposition uses function $\beta,\eta$.
These right adjoints preserve homotopies by function extensionality
for single types and by postcomposing with $p$ and then $q$ for
telescopes. Thus the adjunctions localize. Context homotopies are
computed by identity in the packed type, also in slices.
For the cumulative rules lifting preserves these homotopies by the
identity compatibility. Both positive constructors become equivalences
by the packing homotopy. We recover the localization and section
statements of Lemma~\ref{old}, with the extra condition that $L$
invert the two positive constructors, which holds for the strict
cubical realization.

\subsection{Extensional uniqueness with constructors}\label{sec:unique}
Here a solution includes the computation paths. For an algebra
$c:F(P)\to P$ and displayed algebra $b:F(Y)\to Y$ over it the solution
object consists of a section $g$ and paths $gc\sim bF(g)$ over $c$.
We use $F=1+(-)$ for numbers and constant constructor domains for
the others, with one equation per constructor. In particular the pair
domain is the actual two-step extension. Coproducts in this notation
only index separate equations. With all data in a common universe
the solution object is contractible. Elimination gives its center.
For solutions $(g,\beta),(g',\beta')$ eliminate into
$y\mapsto(g(y)=g'(y))$. The method at a constructor is $\beta$,
followed by the action of the method on the recursive equality if
present, followed by the inverse of $\beta'$. The computation of this
elimination is exactly the square needed for a path of solutions.
This is the homotopy-initial algebra argument of \cite{AGS}.

For the circle let $\mathsf{Data}(Y)$ be a point value together with
a dependent loop above the specified loop. Write $\rho_Y$ for
restriction of a section to this data. The solution object is the
homotopy fiber of $\rho_Y$ at the methods. For two sections $f,g$,
\[
 \mathsf{Data}(x\mapsto (f(x)=g(x)))\simeq
                          (\rho_Y(f)=\rho_Y(g)).
\]
After specifying a path at the point, the other datum on either side
is a square with that path at both ends and dependent actions on the
other edges. The identification follows by path induction for a
general path with variable endpoints, then specialization to the loop.
It identifies restriction with the action of $\rho_Y$ on paths.
Eliminating into this equality family with the composite of the two
computations, the second reversed, connects the solutions. This proves
contractibility, including the edge witness, as in \cite{Soj}.

All arguments take place at universal parameters. Taking either
algebra as constant motive for the other yields inverse maps respecting
constructors. Contractibility identifies composites with identities.
Univalence converts the structured equivalence into a path of codes
with constructors. Once the constructors have been identified, the
elimination data are contractible by the same solution argument.
For positive unit and pairs the constructor itself is invertible and
restriction of sections along it is an equivalence. This recovers
the extensional uniqueness in Lemma~\ref{old}. It also compares the
compatibilities at adjacent levels. After restriction to lower inputs,
both objects can eliminate into the common level by the given
compatibilities. The space of identifications preserving constructors
is contractible by the constant-motive argument. The comparisons of
eliminations are paths in the contractible solution spaces.
For the half-adjoint definition of equivalence in \cite[\S4.5]{Book},
the inverse and first inverse law for an equivalence $f$ form the fiber
over the identity of precomposition by $f$. The remaining inverse
law and triangle form another such fiber over the action of $f$ on
the first law. Both are contractible, so the univalence test used
above applies unchanged.

\subsection{Strict representatives for the weak syntax}\label{sec:strictify}
We now discharge the initiality assertion used in Lemma~\ref{old}.
This part uses the site and section results of \S\ref{sec:real}
through Lemma~\ref{square}. It applies to a weak universe even before
its identity types have acquired their extensional interpretation.

\begin{lem}\label{initiality}
For the old signature of Theorem~\ref{main}, with either range of
identity elimination, and for the explicitly levelled old signature
of Theorem~\ref{book}, restriction of the ordinary initial model to
the weak signature is initial among weak models.
\end{lem}

\paragraph{The signature.}
Use the theories with representable maps of
\cite[\S3.1]{NU}, \cite[\S4.1]{P}. Write $\tau$ from the weak to the
ordinary theory. Universes are representable arrows
$\partial_n:E_n\to U_n$ with cartesian squares for lifts and codes
of the previous bases. For a strict universal property, such as
that of functions, specify a pullback square classifying the actual
dependent product over the universal domain and family. For positive
types specify a code, its constructors and the dependent eliminator
with computation. All data are given on their universal parameters.
A judgmental computation in the ordinary theory becomes a path of
sections in the weak theory. A propositional computation remains a
term of the inner identity family, with its endpoints transported
by the point computations.

For cumulative operations compare the whole restricted choice at
one level with the lift of the preceding one. If $Z$ is the space
of choices at the new level, $Z_0$ that on old inputs with outputs
at the new level, and $\bar a$ the lifted old choice, take
\[
                            Z\times^h_{Z_0}\{\bar a\}.
\]
Thus a comparison for products includes the top arrow of the
classifying square, and one for elimination includes the squares
comparing the computation paths. Nonadjacent comparisons compose
along the freely generated chain of levels. Specify the universes
first, then functions and identities, the positive operations, and
the axioms and circle data in dependency order. Within a group
specify formation and constructors at all levels before elimination.

\paragraph{A small free theory.}
We give the size argument for these signatures. Work with small
finitely complete $\infty$-categories with a class of exponentiable
arrows containing identities and closed under equivalence, pullback
and composition. Maps preserve finite limits, the class and the
associated pushforwards. Equip these categories with the specified
signature, including the comparison data in a map. Between any two
such objects the mapping space is small, being given by conditions
on functors and identifications of the specified data.

Small limits exist. Take the limit of the underlying categories and
test the marked class componentwise. Finite limits are formed
componentwise, since their cones with the universal property have
contractible choice. So are pushforwards along marked arrows.
Indeed slices over a compatible family are limits of the slices,
the evaluation counits are preserved by the transition functors,
and their mapping space equivalences remain equivalences on taking
limits. The projections jointly detect both universal properties.
The specified data are objects, arrows, pullback squares, sections,
cells in mapping spaces and invertibility conditions. Their spaces
are computed by the corresponding limits, including the homotopy
fibers for the adjacent comparisons. This proves the claim also
for the countable signature.

There is a small weakly initial set. For a given structure $C$ choose
a small quasicategory presenting it, with its marked arrows, choices
of finite limits and pushforward counits. The specified generators
and comparison cells can be exhibited by countably many simplices.
Each operation occurs at a single universal parameter for its level
indices. Its diagram and the witnesses of invertibility use finite
shapes or countable resolutions, and the chain of comparisons is
countable. Choose a regular $\theta$ with the data in $H_\theta$ and
take a countable elementary substructure $N\prec H_\theta$ containing
these choices as objects and all the exhibiting simplices individually.
Retain the simplices of $C$ in $N$ with the induced marking.

Here are details of preservation by this restriction. Inner horns are
finite, so they still have fillers. For a finite diagram the selected
limit cone belongs to $N$ and remains terminal among cones, by
elementarity for each finite boundary lifting test for terminality.
Conversely a limit in the subcategory is equivalent there to the
selected cone. This proves agreement on pullback squares as well.
For a marked arrow $p$ and a slice object $g$ retained by $N$, the
chosen counit for $\Pi_p g$ belongs to $N$. It is terminal in the
comma category of maps from a pullback along $p$ to $g$. Use
pullback squares as part of these diagrams, so that each simplex of
the comma category uses finite data with the pullback property just
checked. The same boundary tests give terminality after restriction.
Thus pushforwards exist and are preserved by the inclusion.
Equivalences have finite inverse witnesses, so the marked class
and all specified diagrams restrict as required.

Relabel the resulting countable structures degreewise on subsets of
$\N$. They form a set meeting the weak initiality requirement.
Let $\mathcal D$ be the small full category on these representatives
and take $T=\lim_{D\in\mathcal D}D$. To apply the initial-object
criterion of \cite[\S2.1, Proposition 2.3.2]{NRS} using only small
diagrams, fix any $C$. The category $\mathcal D_{/C}$ is contractible.
Take the limit of its entire diagram in the slice of structures over
$C$, and map a member of $\mathcal D$ into the domain of the limit.
Fullness gives a cone over the identity of $\mathcal D_{/C}$,
contracting it. Thus $\mathcal D$ is coinitial in the small full
category on $\mathcal D,T,C$. There $T$ is the limit of the identity
functor and hence initial. This proves contractibility of the
mapping space from $T$ to each $C$.

Forgetting the target structure now identifies maps of theories out
of $T$ with choices of that structure, by taking the fibers over
the choices. The same argument with ordinary categories gives the
ordinary theory. In either free theory the objects are generated by
the universal families under finite limits and pushforwards along
the marked arrows, and the markings by finite strings of pullbacks
of the families. Indeed close under these operations inside the free
theory, taking a full subcategory, with just those strings marked.
The specified data land there. Initiality splits the inclusion up
to equivalence, proving generation. For a locally small target such
as presheaves or the comma category of \cite[Construction 4.4]{P},
any given small diagram of choices can likewise be placed in a small
full subcategory closed under the required operations. Add one
representative for each finite limit and pushforward of existing
data at each of countably many steps. This suffices for the mapping
property with any specified small diagram of comparisons.

\paragraph{Reduction to one model morphism.}
By restricted Yoneda on the objects of $T$ representable over the
terminal object we have the initial weak model $M_0$
\cite[Theorem 4.7]{P}. Its base $B_0$ is small. This use of
initiality concerns maps to each given model. A right fibration on
a small base is represented by a space-valued presheaf, and all
the comparisons are indexed by the small theory.

It suffices to construct an ordinary model $R_0$ and a morphism
$\tau^*R_0\to M_0$. Indeed $M_0$ will then be a retract by initiality.
Its type and term right fibrations consequently have set-valued
fibers, taking the retraction at a context and identifying its image
under the composite with that context. The argument of
\cite[Proposition 4.25]{P} applies to both signatures. Right
fibrations with set-valued fibers form an ordinary category closed
under finite limits and pushforwards along representables.
By generation all objects of the theory take values there. The
signature in an ordinary category turns the outer paths into
equalities, giving factorization through $\tau$ uniquely up to
contractible choice. The same reasoning for the two components of
the comma category gives full faithfulness on model morphisms.
Thus $M_0$ is in the image of $\tau^*$ and its preimage is initial.

We identify this ordinary initial model with the finite syntax $S$
for both signatures, as in \cite[Remark 5.2]{P} for the core.
Unfold the ordinary initial model into lists of successive displays,
taking as maps all arrows between their interpretations. Evaluation
is fully faithful by definition and essentially surjective by
generation of the marked arrows and \cite[Theorem 4.7]{P}.
The type and term presheaves pull back along evaluation, giving an
equivalent model. Conversely the syntax with its type and term
presheaves is an ordinary model by the universal parameter description
above. Expression recursion interprets it in the list model, and
ordinary initiality gives a morphism back. The composite on lists
is equivalent to the identity by initiality. For the composite $F$
on syntax, start with the terminal isomorphism and extend
$h_\Gamma:F\Gamma\cong\Gamma$ at each binder by the unique
variable-preserving isomorphism. Simultaneous induction on judgments
gives $FA=A[h_\Gamma]$ and $Ft=t[h_\Gamma]$ by preservation of the
specified operations, using the extended isomorphisms for bound inputs.
Applied to the components of substitutions this gives naturality of
$h$, hence the other inverse law.

\paragraph{Realizing the given weak structure.}
Apply the rooted site construction with $K=B_0$. We have a fully
faithful logical embedding
\[
           j_0=\mathbf R S_0:\cP(B_0)\longrightarrow L(\cE)
\]
by the proof of Proposition~\ref{embedding}, before composing with
Yoneda. The universal families of $M_0$ are maps of representables,
by the universe code and comprehension. Choose fibrations
$p_i:Z_i\to Y_i$ between fibrant objects representing their images
under $j_0$, and transport the entire weak structure across those
identifications. We compare objects at any stage by $\gamma r$ in
this single localization. The closed number construction below is
made at the bottom before choosing the first bounds.

Form the $W_i$ of Lemma~\ref{square}. Use its relative component
assertion for each lift of the previous decoding and for the code of
the previous base, and mark the lift by \eqref{partial}. This gives
admissible level inclusions and retains both arrows of the specified
derived squares. For products take the actual product of the decoding
families and its evaluation. Lemma~\ref{prod} and the weak product
square give precisely the derived square to be realized. Choose
composition and classify by Lemma~\ref{square}, relatively on old
inputs when required. Use the same procedure for strict unit and
pairs.

\paragraph{Reflexivity and the positive constructors.}
First take provisional codes and constructors by the relative
section assertion after Lemma~\ref{restrict}. At this step a code is
a section into $U_i$, and a constructor is a section into a pullback
of its decoding. Both are local. In the cumulative case retain the
provisional choices at all levels for this step, and subsequently
compare the replacements with one another. Write $Z$ for the
resulting total family and $c:D\to Z$ for the constructor map.
For identity the base includes both endpoints, and $D$ is the
single extension mapping over their diagonal. For positive unit and
pairs take the identity extension and the double extension. For
binary sums use the coproduct of the two inputs, for the empty type
the empty domain, and for the circle just the point. In each case
$c$ is small by Lemma~\ref{small}, viewing both objects over the
formation parameters before adjoining the endpoints.
Factor $c$ as
\[
             D\xto{\eta}P=L_ZD\xto{\pi} Z,\qquad \pi\eta=c .
\]
The first map is admissible and the second locally trivial. On old
inputs $P$ is the image under $S$ of the preceding replacement,
since \eqref{partial} commutes with base change and $S$. Choose
composition on $P$ over the same base as $Z$ (including both
endpoints for identity), retaining the preceding composition by
the extension argument after Lemma~\ref{restrict}.

To specify the component for reclassification, let $(a,\chi)$ be
the bottom and top maps of the provisional derived square from
$\gamma r Z$ to $\gamma p_i$. Use the square
$(a,\chi\circ\gamma r\pi)$ for $P$. On old inputs prescribe the
preceding strict square followed by the level lift. The required
boundary identification is the preceding comparison path composed
with the lift square, using the adjacent identification of the
provisional data. Apply Lemma~\ref{square} in this relative component.
Precomposing the resulting top-arrow comparison with $\gamma r\eta$
recovers $\chi\circ\gamma r c$ and its adjacent comparison. This
retains the constructor data without using univalence of $p_i$.

Over the parameter of motives and methods, restriction along this
constructor inclusion computes the required homotopy fiber of
sections by \eqref{sections}. Impose the method on the constructor
and the old eliminator on old parameters. Their values agree on the
intersection, and the union is admissible. Thus the weak computation,
including the comparison on that intersection, has a representative
with strict computation. This handles identity elimination also
with a higher motive, by first carrying the inclusion up. For the
circle take the inner loop as a section after the point has been
replaced. We return below to its computation. Function extensionality
and the univalence axioms are sections and use the same relative
choice after their inputs have been constructed.

\subsection{Free constructors and strict computation}\label{sec:replacement}
For numbers work first in the bottom presheaves. Represent the
specified closed carrier by a fibrant $Z$ with actual zero and
successor, using cofibrancy and fibrancy to represent the maps.
The weak code and its identification of the decoded object with $Z$
will be used for classification. For $F=1+(-)$ let $F_Z(Y)$ on
objects over $Z$ be $F(Y)$ mapped to $Z$ by the constructors.
Freely adjoin constructors and extensions of partial sections over
$Z$, with full-domain extension equal to the given value. Explicitly
use $T=F_Z+L_Z$ with $L_Z$ from \eqref{partial} at the bottom.
The generators are
\[
         0,\quad S(n),\quad e(z,\varphi,u),\qquad e(z,\top,u)=u(*).
\]
For the full-domain unit $\eta$, start with $P_0=\varnothing$,
take unions at limits and put
\begin{equation}\label{rank}
 \begin{aligned}
 D_\xi&=\eta(P_\xi)\cup\bigcup_{\zeta<\xi}T(P_\zeta)
                    \subseteq T(P_\xi),\\
 P_{\xi+1}&=P_\xi\amalg_{D_\xi}T(P_\xi).
 \end{aligned}
\end{equation}
Use the inverse of the unit on its image, and the previous values
on earlier generators. These agree by cartesianness of the unit
and the earlier pushouts. Each step is monic, and the two constructor
images are disjoint and monic. At a regular length greater than the
site size every partial section over a representable has appeared
at an earlier stage. Thus all generators act on the union $P$.
Induction on the pushouts gives the universal property. The map
$P\to Z$ is a trivial fibration by the partial section operation.

Include this entire chain in the bounds and take $\mu$ above its
length. Then $s$ preserves \eqref{rank}, the unions and the formula
for partial elements with admissible domains. All attaching monos
become admissible, also after pullback to any parameter. Classify
$sP$ using the given code via $sP\to sZ$ by Lemma~\ref{square},
and lift the resulting code at subsequent levels. We write $P$
also for its image upstairs. If a local trivial fibration $q:E\to P$
carries a compatible $F$-algebra, it has an algebra section, relative
to any such section over old parameters. On the constructors use
the algebra of $E$. On partial section generators lift along the
admissible union of the old generators, full domains and the given
parameter part. The pushouts prove compatibility even when ranks
decrease on restriction.

\paragraph{The computation paths.}
Let $Y\to P$ be the motive over the universal parameter of motives
and methods, $c:F(P)\to P$ the constructors and $b:F(Y)\to Y$ the
methods. Represent a weak solution by a section $f$ and a vertical
path $\beta:fc\leadsto bF(f)$ above $c$. Indeed the two maps from
the section space to the space of lifts over $c$ are compared by a
homotopy equalizer. Actual lines compute this comparison. Evaluation
at both ends is a Kan fibration on section boxes and at one end is
trivial by the endpoint pushout product. Restriction of the space
of pairs $(f,\beta)$ to old parameters is a Kan fibration as well.
First fill the section horn and then the path horn with its
endpoints and old values prescribed. Thus take a representative
already strict with constant computation on old parameters.

Let $E\to P$ be the locally trivial family of vertical paths in $Y$
starting at $f$, with free endpoint. Apply \eqref{partial} to its
constant path section and write
\[
            E'=L_E P\longrightarrow E\longrightarrow P .
\]
Write $q$ for the composite and $e_u:E'\to Y$ for evaluation at
$u$. The fully marked constants form an admissible subobject. Over
$F(E')$ prescribe three sides of a square above $cF(q)$ by
\[
 B(0,t)=\beta_t F(q),\qquad B(u,1)=bF(e_u),\qquad B(1,t)=bF(e_1).
\]
Prescribe the constant square on old parameters at fully marked
constant inputs. This is an admissible condition, including the
nullary input. Fill by endpoint pushout product with the union of
the other two faces and this subobject. The fourth side $B(u,0)$
defines a map $F(E')\to E$. Lift it to $E'$ retaining full marks on
the prescribed constants by local triviality. This gives an algebra
on $E'$ with $q,e_1$ algebra maps. Choose an algebra section $a$ of
$q$, the fully marked constants on old parameters. Then $k=e_1a$
satisfies $kc=bF(k)$ strictly. The path $e_u a$ and square
$B(u,t)F(a)$ connect $(f,\beta)$ to $(k,\mathrm{const})$ in the
solution space relative to the old part.

\paragraph{The circle computation in the old theory.}
The point computation is an outer homotopy and the loop computation
a term of an inner identity type. By the relative point restriction
argument take a path to a strict point solution. Over the parameter
$A$ of the motive and methods $d,\ell$, with old part $A_0$, write
$f_u$ for this path from $f$ to $k$ and $\beta(u,t)$ for its point
computation from $f_u(\mathsf{base})$ to $d$, constant in $t$ at
$u=1$ and on $A_0$. Over $I_u\times I_t\times A$ pull back the
inner dependent identity family over the loop with both endpoints
$\beta(u,t)$. On $t=0$ we have $\atp_{f_u}(\mathsf{loop})$. Keep it
constant in $t$ on $u=1$ and on $A_0$. Fill against
\[
  (\{0\}\into I_t)\cyl
       \big((\{1\}\times A)\cup(I_u\times A_0)\into I_u\times A\big).
\]
At $t=1$ this gives $\ell'_u$ with
$\ell'_1=\atp_k(\mathsf{loop})$ strictly. The relative space of
fillings is contractible by Lemma~\ref{restrict}, since the inclusion
is an admissible $r$-equivalence. Thus at $u=0$ it represents the
specified change of endpoints along $\beta(0,-)$ relative to $A_0$.
In the inner display $\Id(\ell'_u,\ell)$ take at $u=0$ the given
computation transported along this identification, relatively by
\eqref{sections}. Extend it with the prescribed constant section on
$I_u\times A_0$ by endpoint lifting. Its value at $u=1$ is the
required inner computation for $k$ with the specified comparison.

\subsection{The morphism to the initial weak model}\label{sec:retract}
\begin{proof}[Conclusion of the proof of Lemma~\ref{initiality}]
At each step we have chosen a strict representative and a path to
the given datum over the comparisons already chosen. Model the
successive spaces of choices by Kan fibrations, replacing each
forgetful map by its mapping path fibration. The relative component
condition gives the next path over the preceding one by path lifting.
At limit stages take the compatible paths in this tower, which
computes its homotopy limit. We thus have an identification of the
whole structure, including the computation cells, after $\gamma r$.

Take as contexts finite lists of displays from the chosen families,
with all actual substitutions as in \S\ref{sec:admissible}. These
give a small ordinary model $R_0$, since at each length the possible
codes over each context form a set. Its contexts under $\gamma r$
lie in the image of $j_0y_{B_0}$ by induction on display extensions,
using representability of the original families and the comparison
of entire arrows. Full faithfulness gives a base functor
$G:R_0(\star)\to B_0$.

For an auxiliary fibrant parameter $Z$ in the tower write $\nu Z$
for ordinary Yoneda restricted to these contexts and put
\[
 \rho Z(b)=\Map_{L(\cE)}(j_0y_{B_0}b,\gamma r Z),\qquad
                      \theta_Z:\nu Z\to G^*\rho Z .
\]
The map localizes actual substitutions. This also handles parameters
that are not contexts. We check the comma category conditions of
\cite[Construction 4.4, Proposition 4.5]{P}. The functor $\rho$
preserves terminal objects and pullbacks along local fibrations.
On the universal families it recovers the right fibrations of $M_0$
by full faithfulness of $j_0$. For a display string $p:A\to D$ and
$y_{B_0}b\to\rho D$, the pullback of $\gamma r A$ to $j_0y_{B_0}b$
is $j_0y_{B_0}b'$ for the corresponding successive comprehension
$b'$. Thus $\rho p$ is representable and at $b=G\Gamma$ the
comparison is precisely Beck--Chevalley for $\theta$.

For a local fibration $q:Z\to A$, the fiber of $\rho(\Pi_p q)$
at the same point is the space of lifts from $j_0y_{B_0}b'$ to
$\gamma r Z$ over the given arrow by Lemma~\ref{prod}. This computes
$\Pi_{\rho p}\rho q$ there. Ordinary $\nu$ computes the same
transpose by actual context extension. Both comparisons are induced
by evaluation and hence give the pushforward in the comma category.
The remaining data are sections and their comparison paths over
these parameters. The whole structure identification above therefore
gives the morphism $\tau^*R_0\to M_0$. The retract argument proves
the lemma.
\end{proof}

\subsection{Level annotations and the Book notation}
In the old initial syntax the level maps on types are injective.
Indeed the retract just constructed makes the maps on these sets
retracts of monomorphisms in the strict sheaf model, after
identifying the contexts by the retraction equivalence. The fibers
are sets, so the identifications give actual equalities. Thus an
equality of two low codes after lifting descends.

\paragraph{Distinguishing universe symbols.}
We give an auxiliary model in which distinct universes remain
distinct even in a context with an empty-type variable. Start the
site tower at sets. At each step classify small families equipped
with a section. Terms are arbitrary sections. For the family
$d:\widetilde V\to V$ of Lemma~\ref{realign} the pointed classifier is
\[
 \operatorname{pr}_1:\widetilde V\times_V\widetilde V
       \longrightarrow W=\widetilde V
\]
with diagonal section. Given $q:E\to X$ with section $u$, forget
the point in any prescribed boundary square. Extend the underlying
square by Lemma~\ref{realign}, obtaining $b:X\to V$ and
$a:E\to\widetilde V$ with $da=bq$. The pointed square has bottom
map $au$ and top map $(auq,a)$. It is cartesian by base change and
takes $u$ to the diagonal. On the boundary the given top map has
second coordinate $a$. Preservation of the point forces the bottom
map to be $au$ there, and commutativity forces the first coordinate
to be $auq$. Thus both arrows are retained strictly.

Here $s\Omega_0\cong 1\amalg 1$ by Lemma~\ref{site}. Splitting
\eqref{partial} over false and true gives, for any $c:D\to Z$,
\[
            (L_ZD\to Z)\cong
            (Z\amalg D\xrightarrow{[1_Z,c]}Z).
\]
The empty domain gives the first summand and the full domain the
second. In particular every admissible boundary has a complement.
Start with $U_0=W_0$. At the next step classify the preceding
pointed decoding by $S U_i\to W_{i+1}$ and mark the lift, giving
\[
              U_{i+1}=L_{W_{i+1}}(S U_i)
                     \cong W_{i+1}\amalg S U_i .
\]
The decoding and its point pull back from $W_{i+1}$. On an
admissible boundary keep the given marks and use the empty mark
on its complement. Give $U_i$ the singleton code as its point.
Choose a code for this pointed universe in $W_{i+1}$ and insert
it in the first summand of $U_{i+1}$. The level lift is the second
injection, so all earlier universe codes lie in the second summand. The two
summands are disjoint and every context has a global point by
successive use of its specified sections. Thus these codes differ
in every context and stay distinct under further monic lifts.

Products use the pointwise point, pairs the pair of points, sums
the left point and numbers zero in the countable coproduct of
singletons. The coproducts and their eliminations are preserved by
Lemma~\ref{site}, with number recursion on each numeral. Take the
singleton for empty type and circle, using the motive point for
empty elimination and the point method for circle elimination.
For identity let $c:D\to Z$ be the diagonal into the endpoint
pairs. Use $L_ZD$ pointed by the first injection. Reflexivity is
the second injection, so elimination uses the given method on $D$
and the motive point on $Z$. Loop, loop computation, function
extensionality and univalence have their specified points as
sections. Relative pointed classification and preservation of the
two decompositions make these choices commute with raising inputs.

\paragraph{Erasing levels.}
Take the union of the level sets of codes and, disjointly, the term
sets of all types other than the universes. In this common set of
expression values each term set embeds, using the appropriate subset
of codes at a universe. For substitution act on the code or on
the typed term and then embed at its resulting type. This is functorial
even when the resulting type is a universe. Retain the domain,
family, motive and method arguments of expressions, and the indices
of $U_i$ and of univalence at $U_i$. Evaluate any operation at a common
level containing its inputs, using the canonical variable-preserving
isomorphisms for raised binders. Adjacent compatibility gives identical
values for two such choices by raising both further. Variables and
substitution satisfy this assertion by the term bijections. Formation,
constructors and eliminators satisfy it by their respective
compatibilities, including the inner loop computation. Thus induction
on expressions gives substitution, and induction on judgments gives
typed values independent of the derivation. Congruence at a common
level descends to the asserted level by injectivity. Conversely erase
lift and term-identification symbols. The compatibility equations
erase to identical expressions, and raising a code equality follows
by substitution in $x:U_i\vdash x:U_{i+1}$. These two readings recover
the judgments with supplied implicit arguments in the theorem.

\subsection{Strict cubical inductive operations}\label{sec:strictind}
We now realize the inductive rules in each tower, first over $\cE$,
then over $\cQ$. In each case we give the starting families, construct
their strict carriers with composition, classify them, and then solve
the elimination problem over all classified motives. Equivalences of
the starting diagrams are computed after $\gamma r$.

\paragraph{The starting families.}
For the first tower, choose a representative $Z$ of the image under
$j$ of the old algebra. For a closed type this is a bottom fibrant
object with representatives of the constructors. For binary sums the
base $X$ consists of two codes of $U_i$. Choose a bottom fibration
over $Y_i^2$ representing the old universal sum, and include it in
the bound for this step. Pull its $s$ image back along
$X\to s(Y_i^2)$. Its inputs are equivalent after $\gamma r$ to
the current decoded inputs, so \eqref{sections} realizes both
injections from those inputs. This gives a small local $Z\to X$.

In the second tower let $V_e$ denote the two side carriers and take
$Z$ over $V_C\times_X V_H$ to be the graph of a structured
equivalence. The universal side diagrams with constructors are the
images of the old diagrams under $y'J$. For numbers and the empty
type this uses the chosen representatives of the first tower. For
the circle use $\epsilon(m(p))\sim p$ relative to the endpoints.
For sums $X$ consists of two correspondence codes. Their witnesses
give identifications between the corresponding input types after
restriction by Theorem~\ref{classifier}. Transport the universal
sum diagram with both injections along these identifications.

For closed types take the graph in the bottom category. For sums
the derived equivalence just obtained is represented by an actual
section of the pulled-back $E$ of \eqref{graph} over $rX$, by
fibrancy and cofibrancy. Transpose it along $r\dashv s$ and pull
back the fixed $sG$ of that formula. Thus the graph is small over the
pair of values, independently of the size of the new parameter $X$.
A lift of a constructor over the two side values is precisely its
compatibility path in the graph. For successor concatenate the
compatibility at the left input with the action of the right
successor on the graph path. These are derived calculations and so
apply to the graph on replacements. Use bottom fibrancy to take
actual lifts for closed types, and \eqref{sections} for the
injections with domains the two input correspondences. For the
circle use the entire point and attached cylinder below.

\paragraph{Changing sum parameters.}
Before constructing the carrier, make $Z$ with its injections agree
with the preceding level on the admissible inclusion $X_0\into X$
of old sum parameters. In the first tower the two restrictions
are equivalent with injections by \S\ref{sec:unique}. For graphs,
inverting one projection identifies comparisons of spans with paths
between the underlying equivalences, including the homotopies on
the two injections. Compose with a fixed inverse and use the
contractible space of algebra self-maps with identity as center.
This argument uses the solution object at the universal side inputs
pulled back to $rX_0$, so is valid for this variable parameter.

Write $D=X$ in the first tower and $D=V_C\times_X V_H$ in the
second, and put $D_0=D|_{X_0}$. Represent the structured equivalence
from the old family into $Z|_{D_0}$ by \eqref{sections}. Apply
Lemma~\ref{eep} along $D_0\into D$. It gives a small local family
$Z'$ with the old restriction and an equivalence $Z'\to Z$ over $D$.
Transfer each injection by a fiberwise homotopy inverse. On its old
domain the comparison with the old injection gives a homotopy over
$D$. Extend this homotopy from the old domain and the initial end of
the cylinder by filling in $Z'$. The endpoint agrees strictly with
the old injection. In what follows use this adjusted $Z$.

\paragraph{Carriers and their composition.}
For the empty type keep $Z$. For sums let $D'\to Z$ be the
coproduct of the two injection maps and put $P=L_ZD'$. This is small
over $D$ and locally trivially fibered over $Z$. The two injections
are disjoint admissible subobjects since the full mark is admissible
and the two tags are pulled back from $s(1+1)$. On boxes whose
bottom and tube are in one summand use composition in that summand
followed by injection. Being in that summand on the entire tube is
admissible by \eqref{forall-adm}. These prescriptions, full tubes
and boxes whose parameter line is old are closed under \eqref{fill}
and agree on intersections. Extend by \eqref{extendboxes}, using
the ordinary version in the first tower and the two prescribed
fillings in the second. For empty type use the same extension without
constructor prescriptions.

For numbers and the circle work entirely at the bottom before
choosing the first bounds of each tower. For numbers use
\eqref{rank} on $Z$ with the chosen zero and successor. Filter the
boxes by the rank of the bottom, leaving the tube unrestricted.
At each stage prescribe previous caps, the full-tube value, zero
for zero boxes, and the successor of the cap on the predecessor
box for successor boxes. The predecessor bottom lies in the
preceding stage by the monic constructor and pushout description.
These conditions are stable under \eqref{fill}. The prescriptions
agree on intersections, including where a bottom restricts into an
earlier stage. Apply \eqref{extendboxes} using the fibration to the
parameter in the first model or to the two side values in the second.
This constructs the entire operation at the bottom.

For the circle put $D_\circ=1\amalg_{\partial I} I$, attaching both
ends at the point. This models the homotopy pushout since
$\partial I\into I$ is monic. Thus compatibility of the point and
edge gives the derived lift on this whole domain used above. Choose
homogeneous composition on $Z$, simultaneously on the graph in the
second model. Starting at $D_\circ$, freely add partial-section
extensions and a generator $\hcomp(b)$ for each homogeneous box
$b=(\varphi,y,u)$, mapping to the chosen cap in $Z$. Use
\eqref{rank} with homogeneous boxes in place of point constructors,
also identifying a full box with $u(1)$. Use all monos for partial
sections and all faces in the first model, native faces for the
second model's boxes. The partial-section operation again gives
a trivial fibration to $Z$.

For both chains choose a regular length greater than the bottom site
size. Tubes and partial sections at a representable use at most the
size of a representable cylinder and its restrictions, so the chains
supply all the indicated operations at that length. Now take $\mu$
above both lengths and $\lambda$ above the sizes of all the stages.
The embeddings preserve the chains, attaching pushouts and unions
by Lemma~\ref{site}, and preserve box inputs and partial elements by
preservation of products. The attaching subobjects are admissible
after embedding and after change to any motive parameter.
The carriers are small and retain their comparisons to the original
algebras. Encode them with composition by Lemma~\ref{square} in the
first tower and Theorem~\ref{classifier} in the second, using old
inputs for sums. Closed codes at higher levels are lifts.

\paragraph{Weak solutions with fixed side values.}
In the first tower take the solution object of \S\ref{sec:unique}
at the universal parameters for the classified motives and methods.
This is local by Lemma~\ref{prod}. After $\gamma r$ it is the image
under $j$ of the old solution object, including evaluation and the
point and edge restrictions. Indeed the old dependent action on a
variable path and pointwise evaluation on the represented path
agree on reflexivity. Restriction along reflexivity is an equivalence
after localization, so the actions agree also at the specified loop.
The replacements of $Z$ preserve this argument by their equivalences
with constructors. Thus the solution family is locally trivial.

In the second tower let $\mathbf Y$ be a motive and $g_C,g_H$ the
two actual side eliminators. The desired third section has family
\begin{equation}\label{fixed}
       Y'(\mathbf v)=R_Y(\mathbf v,g_C(v_C),g_H(v_H)).
\end{equation}
This is a local fibration on the middle carrier. To find a solution
with these fixed sides, form the triple solution object
$\mathbf{Sol}$ by the product, pair and path formulas of
\S\ref{sec:operations}. For example, for numbers it is
\[
 \sum_{g:\prod_n Y(n)}
    \Path(g(0),d)\times\prod_n\Path(g(Sn),s_n(g(n))).
\]
After restriction its $C$ side $\mathsf{Sol}_C\to X$ is an
equivalence by \S\ref{sec:unique} at the universal syntactic inputs
and Proposition~\ref{syntax-test}, followed by pointwise Kan base
change. The contractibility argument uses paths directly here,
including pointwise function paths. The two projections from the
total correspondence are equivalences, so $\mathsf{Sol}_H\to X$
and the product of the sides over $X$ are also equivalences after
restriction. Thus the local fibration
$R_{\mathsf{Sol}}\to\mathsf{Sol}_C\times_X\mathsf{Sol}_H$ is
locally trivial. Choose a lift at the two given sections with
constant computation paths.

For instance, write $R_N$ for the middle carrier of numbers,
$\mathbf 0,\mathbf S$ for its constructors, and $d^*,s^*$ for
the two method witnesses. At the fixed solutions the fiber of $R_{\mathsf{Sol}}$
is literally
\[
 \sum_{h:\prod_{\mathbf n:R_N}Y'(\mathbf n)}
    \Path_{Y'(\mathbf 0)}(h(\mathbf 0),d^*)
       \times\prod_{\mathbf n:R_N}
          \Path_{Y'(\mathbf S\mathbf n)}
             (h(\mathbf S\mathbf n),s^*_{\mathbf n}(h(\mathbf n))).
\]
Indeed the first projection of the pair supplies a witness for a
function with its two sides fixed. Evaluation is at every related
argument. The remaining lines lie in $Y'$ since the two side lines
are constant. Thus we obtain a section $h$ of \eqref{fixed} with
fiberwise computation paths. We may prescribe a strict solution on
the admissible subobject of old parameters. In the first tower the
solution fibration gives the same conclusion without side constraints.

\paragraph{Forcing the constructor equations.}
For the empty type take $h$ itself. For sums prescribe the given
computation homotopies on the two injections and the constant
homotopy on old parameters. Fill from $h$ against the endpoint
pushout product with this admissible union. The endpoint is the
required $g$.

For numbers deform $h$ to $g$ by rank. At zero use the given
computation path $a$, and at a successor use
\[
          H(0)=a,\qquad
          H(Sn)=b_n * \big(r\mapsto s_n(H(n,r))\big),
\]
where $b_n$ is the successor computation and $*$ fills three sides
of a square to give the composite. On old parameters use the constant
square. At a partial-section generator prescribe the initial value
and the previous attaching domain, including old parameters, and
lift by their endpoint pushout product. The endpoint $g$ has the
strict equations. In \eqref{fixed} the target stays over the given
eliminators throughout.

\paragraph{The circle.}
Let $\mathcal B(Y)$ be the homogeneous boxes on the current stage
and $\mathcal B^\top(Y)$ the full ones. The attaching mono
\[
      \mathcal B_{\rm old}\cup\mathcal B^\top(Y)\into\mathcal B(Y)
\]
is an admissible $r$-equivalence. Indeed
\[
 R_t(b)=(\varphi\vee(t=0),y,
         [\varphi\mapsto u(t\wedge -),(t=0)\mapsto y])
\]
deforms the identity into the full boxes while preserving the
attaching subobject. This works also with all boxes on old parameters
adjoined. Set $v(i)=\hcomp(R_i(b))$. In the absence of type parameters
general composition is homogeneous composition \cite[\S3]{CHM}.
The required eliminator equation is
\begin{equation}\label{hit}
 g(\hcomp(b))=
       \comp^iY(v(i))[\varphi\mapsto g(u(i))]\,g(y).
\end{equation}
Obtain $h$ and its computation on $D_\circ$ by using the solution object
$\sum_g\Path_{\mathsf{Data}(Y)}(\rho_Y g,d)$. With the two side
solutions fixed, a witness for the method data consists of a point of
$Y'$ and a line over the loop with both endpoints that point. A
witness for a path of such data consists of a point homotopy and a
square whose two endpoint edges equal that homotopy. They glue to
a homotopy on $D_\circ$ by its pushout description. This uses the actual
side abstractions and ordinary transposition only for the witness.
Extend that homotopy through the ranks. For partial sections
proceed as before. On new homogeneous boxes prescribe the endpoint
by \eqref{hit}, which only uses prior values of $g$ and agrees on
full boxes. In the simultaneous interpretation the right hand side
uses the third coordinate of simultaneous composition in the motive. Lift against the attaching inclusion into the relative
path endpoint fibration by Lemma~\ref{restrict}. Keep the homotopy
constant on old parameters by including that part in the attaching
domain. In the simultaneous
case the two side equations put the endpoint in \eqref{fixed}.
This forces the three computations strictly.

\begin{proof}[Conclusion of the proof of Theorem~\ref{book}]
The positive localization, extensional uniqueness and weak initiality
arguments give Lemma~\ref{old} for the specified old theory.
The first cubical construction with the inductive operations above
gives \eqref{pj}. The second gives a simultaneous interpretation with
the same two projections and all the additional equations.
The argument in \S\ref{sec:end} now applies verbatim.
\end{proof}

\section{Free declarations and strict contextual models}\label{sec:models}

Fix either pair of theories above. Consider small strict contextual
models with contexts finite lists of extensions and substitutions
given by their components. In the cubical case allow interleaved
dimensions and restrictions, with their external words and faces
fixed by the declared dimensions and constraints. Model maps preserve
all chosen operations strictly. Write $\mathsf H,\mathsf C$ for the
ordinary categories of such models and $R:\mathsf C\to\mathsf H$ for
restriction to pure contexts and the old operations.

Call a map a weak equivalence if terms of image types over image
contexts lift up to identity, and types there lift at their specified
levels up to equivalence. On the cubical side use all contexts.
The type condition follows from the term condition at a universe.
Denote these classes by $W_H,W_C$. Call retracts of models built
from the initial old model by successively freely adjoining types at
specified levels or terms of specified types \emph{cofibrant}. Each
adjoining can be in an existing context.

\begin{thm}\label{morita}
Restriction has a left adjoint $L$. Its unit at every cofibrant old
model is a weak equivalence. Restriction preserves and detects weak
equivalences and induces
\[
             \mathsf C[W_C^{-1}]\simeq\mathsf H[W_H^{-1}].
\]
\end{thm}
\begin{proof}
Present $LM$ by adding a declaration for every type and term of $M$
in its context and the equations for substitution and all its
operations. Maps from this presentation are exactly maps from $M$
into the reduct. For a free model this amounts to adding just the
images of the free declarations.

For a finite sequence of free declarations replace a local constant
$c:(\Gamma\vdash A)$ by a parameter $z_c:\Pi_\Gamma A$, using $U_i$
as $A$ for a type declaration. Bind the telescope in order, after
lifting to a common level. The parameters form a pure old context
$\Delta$. Read $c[\sigma]$ as iterated application to the components
of $\sigma$. Substitution of the iterated abstraction of $c$ for $z_c$
recovers the original term by $\beta$. Both translations commute with
substitution, and on the cubical side the added prefix is $J_0\Delta$,
leaving dimensions and constraints unchanged. Apply the term theorem
under this prefix and substitute back. A finite derivation in any
well-ordered free extension uses finitely many declarations, including
their dependencies by well-founded induction. Lifting passes to
retracts. This gives the unit condition of \cite[Definition 2.4]{Isa}
in the present categories.

We record two-out-of-three in $\mathsf H$. For $M\xto{f} N\xto{g} P$
composition follows by lifting twice. If $g,gf$ are weak equivalences,
lift $gt$ through $gf$ and then lift its identity witness through $g$.
Suppose $f,gf$ are weak equivalences and $t:gA$ over $g\Gamma$ is
given. Pack $\Gamma$ as $D$ with $b:\Gamma\to D$, $r:D\to\Gamma$,
$rb=1$. Write $Y(d)=A[r(d)]$. Lift twice through $f$ to obtain
$e:fD'\simeq D$ and $v_z:fB(z)\simeq Y(ez)$ over $fD'$.
Lift $(gv_z)^{-1}(t[gr(ge(z))])$ through $gf$ to $a:B(z)$.
Then $u(z)=v_z(fa(z))$ maps to the prescribed term after the given
change of variables, up to homotopy. Choose $s$ with $h:es\sim1$.
Transport $u(sd)$ along $h_d$ in $Y$ and substitute $b$. Dependent
action of $t[gr]$ on $gh$ and $rb=1$ give the required homotopy.
All transports may be carried out at a common level and the resulting
identity lowered by identity elimination as in Lemma~\ref{old}.

To prove detection, let $f:M\to N$ be a cubical map with $Rf$ a
weak equivalence. Form the ordered boxes
\[
 Z_M(\Gamma,A)_n=\Tm_M(\Gamma,i_1:I,\ldots,i_n:I\,\vdash A).
\]
They are Kan, and restriction to a face is a Kan fibration since
the specified target box can be added to the tube on that face.
In a pure context, lifting gives surjectivity on components, and
lifting paths gives injectivity. The path space at two terms is
represented by the boxes of the path type. Indeed evaluation of free
lines at both ends is Kan by including the two endpoint faces, and
constant lines are an equivalence by the contraction $r\mapsto
r\wedge s$ with a fresh variable. Iterating the path argument gives
isomorphisms on all homotopy groups.

Induct on the declarations in a general cubical context. A final term
variable is absorbed by $\Pi$ using $\beta,\eta$, moving the fresh
dimensions before it. A final dimension is absorbed by
\[
     \sum_{a_0:A(0)}\sum_{a_1:A(1)}\PathP_{i.A(i)}(a_0,a_1).
\]
Abstract the line with its endpoints and evaluate back. This expresses
the comparison as a retract of one in a shorter context. For a final
basic face substitute its fixed endpoints throughout the preceding
telescope, removing the fixed dimensions and the face. Insertion and
forgetting are inverse by restricted dimension equality. A contradictory
face gives the unique empty system. For a union of faces take the
pullback of the two restrictions over their intersection by systems
and locality. It is a homotopy pullback by the Kan assertion.
Splitting off the last basic face reduces the number of disjuncts
also on the intersection. This proves the comparison is always an
equivalence, hence gives term lifting in all contexts. Preservation
follows by restriction and the identity-path comparison.

Finally construct a functorial free replacement $q:Q M\to M$.
At each finite stage adjoin over each available context a name for
every type of $M$ in its image and over each available type a name
for each term of its image. At the union over $\N$ every such lifting
problem has an exact solution by finite support. Sending generators
to the corresponding generators makes $Q$ functorial. Thus $q$ is a
weak equivalence and $Q$ preserves weak equivalences. By the unit
condition and detection so does $LQ$. We have the natural weak
equivalences $1\leftarrow Q\to RLQ$ and $LQR\to LR\to1$ where in
the latter display we take the composite. Indeed after applying $R$
and precomposing with the unit on $QR$ this composite is $q_R$.
Two-out-of-three and detection finish the proof. These relative
functors and natural weak equivalences also give a size convention
for the displayed localization. Work on any set of models and maps,
closing under the indicated functors and components of the
transformations and taking full subcategories. The equivalence is
given on each such pair of small relative categories by the same
formulas. Their filtered union covers every small diagram. This
expresses the equivalence for all set-sized models in ZFC.
\end{proof}

\section{Two changes of primitive rules}\label{sec:agda}

The same-level Glue of \cite[\S5.1]{VA} and the face quantifier
of \cite[\S4.1]{C} have specific sorts. We examine two changes
independently. The checks below concern the built-in modules of Agda
2.8.0 and 2.9.0. The mathematical implications are stated in terms
of the rules they use.

\subsection{A small code for the universe}
\begin{prop}\label{mixed}
Suppose that with independent $i,j$ the formation rule is
\[
 \frac{A:U_i\qquad [\varphi]\vdash T:U_j\qquad
                      [\varphi]\vdash e:T\simeq A}
      {\Glue[\varphi\mapsto(T,e)]A:U_j}
\]
and ungluing a glued element computes to its base. Then
$\prod_{B:U_0}B$ is inhabited.
\end{prop}
\begin{proof}
Take $A=U_0$, $i=1$, $j=0$ and $\varphi=\bot$. Choose any small
local type on the empty extent, for example the unit type.
The local equivalence and the local part of any glued element are
empty systems. We obtain
\[
    U:U_0,\qquad c:U_0\to U,\qquad E:U\to U_0,\qquad E(cA)\equiv A
\]
by formation, gluing and ungluing. Here is the diagonal of Hurkens
\cite[\S3, p.~269]{Hur} with predicates taking values in $U$.
Write $[a]=E(a)$ and set
\[
 PX=X\to U,\qquad HX=PX\to U,\qquad
 V=\prod_{a:U}(H[a]\to[a])\to H[a].
\]
Define
\[
 \begin{aligned}
 t &: HV\to V,& t(h)(a)(f)(p)&=h(\lambda x.\,p(f(x(a)(f)))),\\
 r &: V\to HV,& r(x)&=x(cV)(t),\\
 s &: V\to V,& s(x)&=t(r(x)).
 \end{aligned}
\]
Then $r(t(h))(p)\equiv h(p\circ s)$. Put
\[
 \begin{aligned}
 C(p)&=\prod_{x:V}([r(x)(p)]\to[p(x)]),&
 w&=t(\lambda p.\,c(C(p))),\\
 D(x)&=\prod_{p:PV}([r(x)(p)]\to[p(sx)]).
 \end{aligned}
\]
For $k:C(p)$ we have $L_p(k)=k(w)(\lambda x.\,k(sx)):[p(w)]$
since $[r(w)(p)]\equiv C(p\circ s)$. In particular
$d=\lambda p.\,L_{p\circ s}:D(w)$ and
$S_x(h)(p)=h(p\circ s)$ defines $S_x:D(x)\to D(sx)$.
For $B:U_0$ take $\delta(x)=c(D(x)\to B)$. Now
\[
       b=\lambda x\,k\,h.\,h(\delta)(k)(S_x(h)):C(\delta),
                \qquad L_\delta(b)(d):B .
\]
Abstraction over $B$ proves the claim.
\end{proof}

The module \texttt{GlueLevels.agda} takes the local type to be its
own empty datatype. The single type formation uses
\texttt{primGlue} with base \texttt{Set} at face \texttt{i0}.
The result has type \texttt{Set}. The term operations are the
primitive gluing and ungluing operations \cite{Ag}. The declaration
\texttt{all} has the type in Proposition~\ref{mixed}.

\subsection{Quantification followed by interval reversal}
\begin{prop}\label{forall}
Let $F(x,y)=\mathsf{forall}(\lambda i.\,i\vee(x\wedge\neg y))$
be interval-valued. Suppose the open reduction gives $x\wedge\neg y$
and the diagonal reduction gives $F(x,x)\equiv0$. With the endpoint
witnesses, partial systems and transport of \texttt{Forall.agda}
there is a closed term of the empty type.
\end{prop}
\begin{proof}
The open reduction checks the identity function at type
\[
 \mathsf{cover}_{x,y}:
 \mathsf{IsOne}(\neg F(x,y))\longrightarrow\mathsf{IsOne}(\neg x\vee y).
\]
Substitute $y=x$ in this typed function. By diagonal reduction the
domain now has the canonical witness of $\mathsf{IsOne}(1)$.
Consequently we have a witness of $\mathsf{IsOne}(\neg x\vee x)$
for every $x$. On that boundary give the unit type at zero and the
empty type at one. Evaluating this partial system at the witness
produces a line of types with those endpoints. Transport the element
of the unit type along it.
\end{proof}

In the indicated releases the quantifier \texttt{primFaceForall}
has type $(I\to I)\to I$. The reduction decomposes the input into
conjunctive branches, removes branches containing the bound dimension
and rejoins the remainder. Decomposition removes branches assigning
opposite endpoints to one variable \cite{Ag}. Hence the second branch
$x\wedge\neg y$ survives with distinct variables and disappears on
the diagonal. The step $\neg F(x,y)$ uses interval reversal on the
output. In the face lattice the two opposite endpoint faces already
have empty meet. In the interval of \S\ref{sec:real},
$\star\wedge\neg\star=\star$, so the two equations for an interval
operation contradict each other at $\star$.

\paragraph{Separation.}
Appendix~\ref{sec:spaces} gives a single separating model for both
pairs of rules in ZFC, including the circle. The two modules in
Appendix~\ref{sec:agdacode} each derive a term of the locally
declared empty type using only Agda's built-in library.

\appendix
\section{A separating model with the circle}\label{sec:spaces}

We give a direct model independent of the two inverse laws and of
weak initiality. Start with the presheaves on $\DM$ and the
representable interval $I$. The cylinder of $yn$ is $y(n+1)$.
Interpret syntactic faces by their endpoint subobjects. On a
representable cylinder the generic point tests membership in the
universal quantifier, giving the deletion formula. Use the tower
of \S\ref{sec:sites} with $sI$ and all admissible faces for
composition. Lemmas~\ref{realign} and \ref{ambient} give the
universes of small families with composition. Mark lifts by
\eqref{partial}, retaining old inputs and the local Glue square.
The universe operation is \eqref{ucomp}. This construction uses
only filling. Restriction along $J_0$ supplies the old operations.

Interpret empty type and unit by the initial and terminal objects,
sums by coproducts and numbers by the countable coproduct of
singletons. These are small and the coproducts are preserved at
every step. A line into such discrete tags is constant by $r\dashv s$
and connectedness of bottom representable cylinders. Thus number
composition returns the bottom value, and sum composition splits
by the bottom tag and composes in that summand. Elimination uses
the actual coproducts and ordinary recursion on the numeral index.

At the bottom start at $P_0=1\amalg_{\partial I}I$. Freely adjoin
homogeneous composition by
\[
 P_{\xi+1}=P_\xi\amalg_{
   \mathcal B^\top(P_\xi)\,\cup\,\bigcup_{\beta<\xi}\mathcal B(P_\beta)}
                   \mathcal B(P_\xi),
\]
where $\mathcal B$ denotes homogeneous boxes, the full boxes are
attached by the terminal tube value and earlier boxes by their
given caps. Take unions at limits. A regular length greater than
the site size suffices as in \S\ref{sec:strictind}. Choose the
first bounds to preserve the entire chain and include its objects.
At any higher stage a point method and a dependent loop glue to a
section on $sP_0$. On new boxes use \eqref{hit} with the filling
$v$ in the final carrier. Its right hand side evaluates the section
only on earlier elements. On full boxes the value is the terminal
tube value, and repeated boxes retain their old values. The pushouts
give a section with all three strict computations. This recursion
on universal parameters commutes with restriction to old inputs.

Finally a global element of the initial object would restrict by
$r$ to a global element of the empty presheaf. Its code is already
in $U_0$, so a closed term of $\prod_{B:U_0}B$ would also give such
an element. This separates the two conclusions of
\S\ref{sec:agda} from the respective old rules.

\clearpage
\section{Two counterexamples in Cubical Agda}\label{sec:agdacode}
\begingroup
\lstdefinestyle{agda}{
  basicstyle=\ttfamily\fontsize{9.6}{10.6}\selectfont,
  columns=fullflexible,keepspaces=true,showstringspaces=false,
  morekeywords={module,where,open,import,using,renaming,data},
  keywordstyle=\bfseries\color{link},
  emph={primGlue,primFaceForall,impossible},emphstyle=\color{link}\bfseries,
  frame=tb,framesep=5pt,framerule=0.4pt,rulecolor=\color{link!45},
  xleftmargin=6pt,xrightmargin=6pt,aboveskip=11pt,belowskip=9pt,
  literate={→}{{$\to$}}1 {λ}{{$\lambda$}}1 {φ}{{$\varphi$}}1
           {δ}{{$\delta$}}1 {≃}{{$\simeq$}}1 {∧}{{$\wedge$}}1
           {∨}{{$\vee$}}1 {⊤}{{$\top$}}1
}
\subsection[Mixed-level Glue]{Mixed-level Glue\hfill
  {\normalfont\normalsize\ttfamily GlueLevels.agda}}
At the empty face, \texttt{primGlue} yields a small code type for \texttt{Set}.
In Proposition~\ref{mixed}, $c$, $E$, $t$ and $r$ correspond to
\texttt{code}, \texttt{El}, \texttt{pack} and \texttt{unpack}, respectively.
\begin{lstlisting}[style=agda]
{-# OPTIONS --safe --cubical #-}
module GlueLevels where
open import Agda.Primitive.Cubical using (i0; isOneEmpty; Partial)
open import Agda.Builtin.Cubical.Glue
  using (primGlue; prim^glue; prim^unglue; _≃_)

data Empty : Set where
e : Partial i0 (Empty ≃ Set)
e = isOneEmpty {A = λ _ → Empty ≃ Set}
U : Set
U = primGlue Set {φ = i0} (λ _ → Empty) e

code : Set → U
code A = prim^glue {A = Set} {φ = i0} {T = λ _ → Empty}
                   {e = e} (isOneEmpty {A = λ _ → Empty}) A
El : U → Set
El x = prim^unglue {A = Set} {φ = i0} {T = λ _ → Empty} {e = e} x

P H : Set → Set
P A = A → U
H A = P A → U
V : Set
V = (a : U) → (H (El a) → El a) → H (El a)

pack : H V → V
pack t a f p = t (λ x → p (f (x a f)))
unpack : V → H V
unpack x = x (code V) pack
s : V → V
s x = pack (unpack x)

Closed : P V → Set
Closed p = (x : V) → El (unpack x p) → El (p x)
w : V
w = pack (λ p → code (Closed p))
ind : (p : P V) → Closed p → El (p w)
ind p c = c w (λ x → c (s x))

D : V → Set
D x = (p : P V) → El (unpack x p) → El (p (s x))
step : (x : V) → D x → D (s x)
step x h p = h (λ y → p (s y))
base : D w
base p = ind (λ y → p (s y))

all : (B : Set) → B
all B = ind δ proof base
  where
  δ : P V
  δ x = code (D x → B)
  proof : Closed δ
  proof x k h = h δ k (step x h)

impossible : Empty
impossible = all Empty
\end{lstlisting}

\clearpage
\subsection[Interval-valued face quantification]{Interval-valued face quantification\hfill
  {\normalfont\normalsize\ttfamily Forall.agda}}
Agda checks \texttt{cover} with distinct variables $x$ and $y$.
On the diagonal, \texttt{cover x x itIsOne} supplies the witness
in Proposition~\ref{forall}. It turns \texttt{boundary} into a line
of types along which \texttt{primTransp} transports \texttt{tt}
from the unit type to the empty type.
\begin{lstlisting}[style=agda,basicstyle=\ttfamily\fontsize{10.5}{13.2}\selectfont]
{-# OPTIONS --safe --cubical=no-glue #-}
module Forall where

open import Agda.Primitive.Cubical
  renaming (primIMin to _∧_; primIMax to _∨_; primINeg to ~_)
open import Agda.Builtin.Cubical.HCompU using (primFaceForall)
open import Agda.Builtin.Unit using (⊤; tt)

F : I → I → I
F x y = primFaceForall (λ i → i ∨ (x ∧ (~ y)))

cover : (x y : I) → IsOne (~ (F x y)) → IsOne ((~ x) ∨ y)
cover x y h = h

data Empty : Set where

boundary : (x : I) → Partial ((~ x) ∨ x) Set
boundary x (x = i0) = ⊤
boundary x (x = i1) = Empty

impossible : Empty
impossible = primTransp (λ x → boundary x (cover x x itIsOne)) i0 tt
\end{lstlisting}

\subsection{Checking the modules}
Save each listing as a UTF-8 file with the indicated name. Both
modules use only the built-in library.

\paragraph{Agda 2.9.0.}
Run the following commands in the directory containing the two files.
The second module disables Glue, isolating the face quantifier.
\begin{lstlisting}[basicstyle=\ttfamily\small,columns=fullflexible,keepspaces=true,xleftmargin=6pt]
agda --no-libraries --ignore-all-interfaces --double-check GlueLevels.agda
agda --no-libraries --ignore-all-interfaces --double-check Forall.agda
\end{lstlisting}

\paragraph{Agda 2.8.0.}
Keep \texttt{GlueLevels.agda} unchanged. In \texttt{Forall.agda}
replace only the first line with
\begin{lstlisting}[basicstyle=\ttfamily\small,columns=fullflexible,keepspaces=true,xleftmargin=6pt]
{-# OPTIONS --safe --cubical #-}
\end{lstlisting}
Run the same two commands. In both releases each file type-checks
independently, including the declaration \texttt{impossible} of the
locally defined type \texttt{Empty}.
\endgroup

\end{document}